\pdfoutput=1
\documentclass[11pt,a4paper]{article}
\usepackage{qgc}
\RequirePackage{amsmath,amssymb,amsthm}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}{Remark}[section]
\usepackage{qgc-notation}
\hypersetup{
  pdftitle={Entanglement from the Diosi-Penrose Model: An Exact Criterion, and Why It Stays Small at Any Distance},
  pdfsubject={Exact entanglement criterion for the Tilloy-Diosi / Diosi-Penrose master equation on position branches; entangling rate against the model's own dephasing rate},
  pdfkeywords={Diosi-Penrose model, Tilloy-Diosi model, gravitationally induced entanglement, classical gravity, separability, canonical correlation, negativity}
}
\newcommand{\rmax}{\rho_{\max}}
\newcommand{\sth}{s_*}
\newcommand{\Gsat}{\Gamma_{\rm sat}}
\newcommand{\Gent}{\Gamma_{\rm ent}}
\newcommand{\seff}{\sigma_{\rm eff}}
\newcommand{\Rr}{\mathcal{R}}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\makeatletter
\newcommand{\compacttoc}{\begingroup\footnotesize\setcounter{tocdepth}{1}%
  \renewcommand*\l@section[2]{\@dottedtocline{1}{0em}{1.6em}{##1}{##2}}%
  \vspace{-2.2em}\tableofcontents\endgroup}
\makeatother
\title{Entanglement from the Di\'{o}si--Penrose Model:\\An Exact Criterion, and Why It Stays Small at Any Distance}
\author{\qgcauthor}
\date{December 9, 2026}

\begin{document}
\maketitle
\begin{abstract}
Trillo and Navascu\'{e}s showed that the Di\'{o}si--Penrose model, in the Tilloy--Di\'{o}si form with
the same smearing length $\sigma$ in force and noise, entangles two masses in superposition when they
are closer than about $2.2\,\sigma$, and asked whether gravitationally induced entanglement can be observed
beyond that distance. We answer for two rigid bodies whose branches are position eigenstates on finite
sets, without kinetic term, for noise strength $C$. One kernel, the Coulomb energy of the smeared bodies,
sets both the Newtonian coupling and the correlated noise, and the question becomes a single geometric
comparison: a product state becomes entangled if and only if the largest canonical correlation between
neutral charge patterns on the two branch sets exceeds $C/\sqrt{1+C^2}$. Below this threshold the
evolution is a separable operation at all times, and is implemented by one round of local operations and
classical communication (LOCC) with real-valued outcomes: on each pair of finite branch sets, entangling and
not being LOCC coincide. The published critical distances are two-branch cases of
the criterion: for parallel two-branch superpositions the supremum is $2.21\,\sigma$ at $C=1$, and a
straddling geometry reaches $2.74\,\sigma$. With many branches there is no critical distance. What limits
the effect is the model's own dephasing, which sits in the same quadratic form. For bodies of effective
size $\seff$ ($\sigma$ for point masses) separated by a slab of width $d\gg\sigma$, the entangling rate at
$C=1$ is at most $0.12\,\seff/d$ times the single-body dephasing rate, to leading order in $\sigma/d$.
For branches more than $\seff$ apart the entanglement is therefore transient and, if well separated,
a fraction of order $\seff/d$ of what unitary Newtonian gravity gives; below $\sigma$ it can last for
days. Entanglement of the size unitary gravity predicts still excludes the model; the inference from any
detected entanglement beyond a fixed multiple of $\sigma$ does not hold.
\end{abstract}
\compacttoc
\clearpage
\section{Introduction}
\label{sec:intro}

\subsection*{The question}

If gravity is a quantum channel, two masses that are each in a superposition of positions become entangled
through their gravitational interaction, and the detection of that entanglement has been proposed as a
witness of the quantum nature of gravity~\cite{Bose2017,Marletto2017}. The witness needs a classical
benchmark. The Di\'{o}si--Penrose model~\cite{Diosi1987,Diosi1989,Penrose1996}, in the form of Tilloy and
Di\'{o}si~\cite{TilloyDiosi2016,TilloyDiosi2017}, is one. Its Newtonian field is sourced by continuously
monitored mass densities, smeared over a length $\sigma$, and the monitoring dephases superpositions of
position, a decoherence that the positivity of the dynamics forces~\cite{KafriTaylorMilburn2014}. Trillo
and Navascu\'{e}s showed that this model nevertheless entangles two masses, in the same geometries in which
the quantum prediction is made~\cite{TrilloNavascues2025}. For two branches per mass they found critical
distances $d_c$, about $0.85\,\sigma$ for collinear superpositions of vanishing size and $2.21\,\sigma$ for
transversal superpositions of diverging size, and asked: ``Is there a way to observe GIE [gravitationally
induced entanglement] beyond $d_c$?'' We answer in the form: for which states does the model entangle two
masses, and how much?

\subsection*{Why it was open}

Later work quotes $d_c\approx0.85\,\sigma$ as the separation below which the model
entangles~\cite{AngeliCarlesso2025,DiBiagio2025}. That is correct for small packets with two branches;
nothing was known for more. Aspelmeyer compared the two-branch rates and argued that, for solid spheres
that cannot overlap and a delocalisation limited by electromagnetic shielding, the model dephases faster
than it entangles in any table-top experiment; he named the version with a free smearing length as a
loophole to be exploited or closed~\cite{Aspelmeyer2026}. The bounds below give his conclusion for every
state and without the shielding assumption: for spheres of radius $R\gg\sigma$ that do not overlap, the
entangling rate at $C=1$ is at most $0.17$ of the dephasing rate (Section~\ref{sec:rate}). Feng, Vedral and Marletto accept that the model
entangles and attribute this to its non-local monitoring, which the locality premise of the witness
theorem excludes~\cite{FengVedralMarletto2025}; that concerns what the witness shows, where the present
paper concerns what the model does. Wang, Pedernales and Plenio, in a study of local error correction, gave a
separability lemma for one pair of coupled operators, found the Di\'{o}si--Penrose dynamics of their
two-level codes separable outside a small region of $d/\sigma$, and left the exact classification as
``beyond our scope''~\cite{WangPedernalesPlenio2026}. With more than two branches per mass several
operators are coupled at once, and a condition on each pair does not in general give a condition on the
whole. An exact answer needs a structure that decouples them.

\subsection*{The answer}

The structure exists. The model uses one kernel, the Coulomb energy between smeared mass distributions,
three times: for the Newtonian coupling of the two bodies, for the noise that is correlated between them,
and for the dephasing of each body by itself. With no kinetic term, two rigid bodies in a product state on
finite sets of position branches therefore become entangled if and only if
\begin{equation}
  \rmax(S_A,S_B)\;>\;\frac{C}{\sqrt{1+C^2}},
  \label{eq:headline-criterion}
\end{equation}
where $\rmax$ is the largest canonical correlation~\cite{Hotelling1936} between neutral charge patterns on
the two branch sets, the cosine of the smallest angle between them with the Coulomb energy as inner
product, and $C\geq1$ is the noise strength ($C=1$ in~\cite{TrilloNavascues2025}). Below the threshold the
evolution is a separable operation for all time (Theorem~\ref{thm:criterion}). It is then exactly one
round of local operations and classical communication (Theorem~\ref{thm:locc}), which closes, for the pair
generator of~\cite{WangPedernalesPlenio2026}, the gap those authors left open between separable and local
dynamics; the mechanism is that of the local-record regime of Miki \emph{et
al.}~\cite{MikiLiMaLiuChen2026}, and Fabiano \emph{et al.}\ give the general minimal-noise condition for
non-entangling models~\cite{FabianoFujitaMatsumuraCarney2026}. Braccini \emph{et al.}\ give the
two-branch form of the condition for superpositions along the line of separation and any noise kernel
above the minimal one, and show that entanglement in that geometry requires a smearing that weakens the
Newtonian force by at least $84\%$~\cite{BracciniPanellaSerafiniBoseOppenheim2026}; for the present model
their condition is the two-branch case of Eq.~\eqref{eq:headline-criterion}, and transversal and many-branch
states lie outside its hypotheses.

Two branches per body give one pattern each, and the published critical distances follow. Many branches
give each body a space of patterns, and two such spaces can be aligned at any separation: the model has no
critical distance. What it has is a limit on the size of the entanglement, which is produced at a rate
$\Gent$ that is a small fraction of the rate $\Gsat$ at which the same dynamics dephases each body,
\begin{equation}
  \frac{\Gent}{\Gsat}\;=\;\frac{\sqrt{\pi}\,\kappa}{C}\,\frac{\seff}{d}
  \;\leq\;0.12\,\frac{\seff}{d}\qquad(C=1,\ \text{slab-separated supports},\ \sigma\ll d).
  \label{eq:headline-ratio}
\end{equation}
Here $\kappa$ is a dimensionless rate constant, $d$ the width of a slab that separates the branches of the
two bodies, $\Gsat = C\,Gm^2/(\sqrt{\pi}\,\hbar\,\seff)$ the saturated Di\'{o}si--Penrose dephasing rate,
and $\seff$ the effective size of a smeared body ($\seff=\sigma$ for point masses). The bound is the
leading order in $\sigma/d$; for planar supports the coefficient is $0.13$ at $d=10\,\sigma$ and $0.18$ at
$d=3\,\sigma$. When the branches of each body are further apart than $\seff$, the entanglement
therefore peaks at about $\Gent/(2e\Gsat)$, half a dephasing time after preparation, and then decays.
Superpositions smaller than $\sigma$ dephase more slowly, and there the entanglement can survive for more
than a day, as Trillo and Navascu\'{e}s found~\cite{TrilloNavascues2025}. For
the design of Bose \emph{et al.}~\cite{Bose2017} at $C=1$ the two-branch state is entangled only if
$\sigma>524~\mu$m, and for $\sigma$ below the radius of the masses the best Gaussian sheet
entangles at $8.6\times10^{-3}~\mathrm{s}^{-1}$ while each mass dephases at $86~\mathrm{s}^{-1}$.

\subsection*{What is not shown}

The ``if and only if'' is a statement about position-eigenstate branches. For wavefunctions whose support
has interior the canonical correlation is one, and we give no bound on what wavepackets of finite width
produce. Beyond the initial rate, and a criterion for narrow Gaussian packets in the quadratic
approximation (Section~\ref{sec:discussion}), all results are for a vanishing kinetic term. The preparation of a
many-branch state, during which the same dephasing acts, is not modelled. The law for the size of the
entanglement is derived at leading order without an error bound; the proven bound needs many branches,
more than a few $\sigma$ apart. The two-branch optimum over all geometries rests on a numerical search and
a computer-assisted ceiling, and the best rate constant is conjectured, not proven.
Section~\ref{sec:discussion} gives the full scope.

\section{The idea: one kernel, one comparison}
\label{sec:idea}

In the Di\'{o}si--Penrose model the pull between two bodies and the noise that decoheres them are one
quantity, the Coulomb energy $\ip{u}{v}=\int\!\!\int u(x)v(y)/|x-y|$ between smeared mass distributions.
Entanglement then becomes a matter of one angle against one number.

\emph{One kernel.} In the master equation, Eq.~\eqref{eq:master}, the Newtonian interaction and the
monitoring noise integrate the same smeared mass density against the same kernel $1/|x-y|$. On position
branches a coherence sees only the difference of two mass distributions. For one body with branches $a$,
$a'$ this is a dipole: the smeared body at $a$, minus the smeared body at $a'$. Let $u$ and $v$ be such
dipoles of bodies $A$ and $B$, weighted by the masses. With no kinetic term, the coherence between the
configurations $ab$ and $a'b'$ acquires the Newtonian phase and decays at a rate proportional to
$C\,\|u+v\|^2=C\,(\|u\|^2+\|v\|^2+2\ip{u}{v})$, with $\|u\|^2=\ip{u}{u}$ (Eq.~\eqref{eq:Lambda}). The
norms dephase each body by itself, at the Di\'{o}si--Penrose rate; the cross term is noise correlated
between the bodies; the Newtonian phase is the same Coulomb energy, evaluated between them. A classical
field that pushes two bodies must also decohere them~\cite{KafriTaylorMilburn2014}; here push and
decoherence are one bilinear form.

\emph{One comparison.} Entanglement first appears as a negative eigenvalue of the partial transpose. Its
witness reads a neutral pattern $q_1$ on the branches of $A$, a combination of such dipoles, and a pattern
$q_2$ on those of $B$. At first order in time the eigenvalue has the sign of
\begin{equation}
  C\,\|q_1\|^2+C\,\|q_2\|^2-2\,\mathrm{Re}\big[(C+i)\ip{q_1}{q_2}\big].
  \label{eq:idea-form}
\end{equation}
The first two terms are the cost, the dephasing of the collective coherences that the witness reads. The
last is the gain: the force supplies the $i$, the correlated noise the $C$, and with the best relative
phase it is $2\sqrt{1+C^2}\,|\ip{q_1}{q_2}|$. Cost and gain are measured in one metric, so their comparison
is an angle: with the best relative scale the form is negative if and only if the cosine
$|\ip{q_1}{q_2}|/(\|q_1\|\|q_2\|)$ exceeds $C/\sqrt{1+C^2}$. Masses, amplitudes and time do not enter.
Noise alone would put the threshold at one, which no cosine exceeds; the force brings it down, to
$1/\sqrt2$ at $C=1$. The patterns always split into pairs of directions, one on each body, that couple to
no other pair; below the threshold the evolution on each pair is a mixture of local operations, and the
state stays separable for all time.

\emph{Two branches: one dipole each.} With two branches a body has a single pattern, so the geometry fixes
the angle. For two long dipoles side by side at distance $d$, each end faces the like end of the other: the
mutual energy is that of two smeared points at distance $d$, the self-energy that of one, and the cosine is
their ratio, $\sqrt\pi\,\sigma\operatorname{erf}(d/2\sigma)/d$, which falls below $1/\sqrt2$ at
$d=2.21\,\sigma$. Other geometries change the number, not the conclusion: one fixed direction per body is
aligned with the other only within a few $\sigma$. These are the critical distances
of~\cite{TrilloNavascues2025}.

\emph{Many branches: a condenser.} With many branches each body has a space of patterns, and two spaces can
contain nearly parallel vectors where two given vectors do not. Spread the branches of $A$ over a disc of
radius $a$, those of $B$ over the same disc displaced by the gap $d$, and give both the same uniform
charge. Their difference is a charged parallel-plate condenser, whose field is confined to the gap: its
energy is smaller than the self-energy of one plate by a factor of order $d/a$, and the cosine is one minus
a term of that order. Discs several gaps wide carry nearly parallel patterns, however large $d/\sigma$ is.
(A distant copy of each disc with the opposite charge, the two copies facing each other at the same gap
$d$, makes the patterns neutral; the self-energies of the
single smeared points enter divided by the number of branches.) There is no critical distance.

\emph{Why the entanglement stays small.} The form~\eqref{eq:idea-form} fixes the size as well as the sign.
Its gain is a Newtonian energy at distance $d$, so the negative eigenvalue grows at a rate $\Gent$ of order
$Gm^2/(\hbar d)$ at most. Meanwhile each pair of branches of one body dephases at a rate set by the body's
own self-energy, which saturates for a rigid body: two positions further apart than the effective size
$\seff$ of the smeared body dephase at $\Gsat=CGm^2/(\sqrt\pi\,\hbar\,\seff)$, however far apart they are.
Many branches dilute the self-energy of the pattern that the witness reads, which is how they make the sign
negative; they do not dilute the dephasing of the state that carries it. At leading order, for many
branches, $\lambda_{\min}(t)\simeq-\Gent\,t\,e^{-2\Gsat t}$, with one factor $e^{-\Gsat t}$ for the
coherence on each body and $\Gent/\Gsat=O(\seff/d)$. The entanglement grows for half a dephasing time,
peaks at $\Gent/(2e\Gsat)$, and decays.

\section{The model and the criterion}
\label{sec:criterion}

\subsection{The master equation in the position basis}

The Tilloy--Di\'{o}si dynamics with smeared force and noise, in the notation
of~\cite{TrilloNavascues2025} with a noise strength $C$, is
\begin{equation}
  \dot\rho=-\frac{i}{\hbar}[H,\rho]+\frac{G}{2\hbar}\int\!\!\int\frac{d^3r\,d^3s}{|\mathbf r-\mathbf s|}
  \Big(-C\,\big[\mu_\sigma(\mathbf r),[\mu_\sigma(\mathbf s),\rho]\big]
  +i\,\big[\mu_\sigma(\mathbf r)\mu_\sigma(\mathbf s),\rho\big]\Big),
  \label{eq:master}
\end{equation}
with $\mu_\sigma$ the mass density smeared by a normalised Gaussian of standard deviation $\sigma$. The
second term is the Newtonian interaction of the smeared densities, the first the monitoring noise; both
carry the same density and the same kernel. In measurement-and-feedback realisations $C\geq1$, and $C=1$ is
the least-decoherence point~\cite{TilloyDiosi2016,TilloyDiosi2017}, the case
of~\cite{TrilloNavascues2025}.

Two rigid bodies $A$, $B$ with masses $m_A$, $m_B$ carry their centres as quantum degrees of freedom. Let
$g_a$ be the $\sigma$-smeared unit-mass density of body $A$ centred at $a$, and $g_b$ that of $B$. On
charge densities use the Coulomb form $\ip{u}{v}=\int\!\!\int u(x)v(y)/|x-y|$ and put
\begin{equation}
  f_A(a,a')=\ip{g_a}{g_{a'}},\qquad f_B(b,b')=\ip{g_b}{g_{b'}},\qquad F(a,b)=\ip{g_a}{g_b}.
  \label{eq:kernels}
\end{equation}
For point masses all three equal $f(r)=\operatorname{erf}(r/2\sigma)/r$, with $f(0)=f_0=1/(\sqrt{\pi}\,\sigma)$.
With $H=0$, Eq.~\eqref{eq:master} acts on position matrix elements multiplicatively,
\begin{align}
  \rho_t(ab,a'b')&=\rho_0(ab,a'b')\,\exp\!\Big[\frac{Gt}{\hbar}\,\Lambda(ab,a'b')\Big],\label{eq:solution}\\
  \Lambda&=i\,m_Am_B\big[F(a,b)-F(a',b')\big]-\frac{C}{2}\,\big\|m_A(g_a-g_{a'})+m_B(g_b-g_{b'})\big\|^2 .
  \label{eq:Lambda}
\end{align}
The norm is the Coulomb norm, $\|u\|^2=\ip{u}{u}$. Expanded, the real part is
$-C\,[m_A^2D_A+m_B^2D_B+m_Am_B\,\delta]$ with $D_A=f_A(a,a)-f_A(a,a')$, $D_B$ likewise, and
$\delta=F(a,b)+F(a',b')-F(a,b')-F(a',b)$. The local terms $D_A$, $D_B$ are the Di\'{o}si--Penrose
dephasing of each body; $\delta$ is the correlated part of the noise.

\subsection{The criterion}

A state is a \emph{branch state} on finite sets $S_A$, $S_B$ of centre positions if it is supported on
$S_A\times S_B$; for a product state $\psi_A\otimes\psi_B$ write $p_a=|\psi_A(a)|^2$, $r_b=|\psi_B(b)|^2$.
The branches are position eigenstates (Section~\ref{sec:discussion} discusses wavepackets). We use two
measures of separation: the \emph{closest approach}, the smallest distance between a branch of $A$ and a
branch of $B$; and the \emph{slab separation} $d$, for which some plane has all branches of $A$ on one side
and all branches of $B$ on the other, at normal distance at least $d$. The second implies the first and
forbids one body from sitting between the branches of the other.

\begin{definition}
Let $V_A=\mathrm{span}\{g_a-g_{a'}:a,a'\in S_A\}$ and $V_B$ likewise: the neutral charge patterns on the
branch sets. Their largest Coulomb canonical correlation is
\begin{equation}
  \rmax(S_A,S_B)=\sup\Big\{\frac{|\ip{u}{v}|}{\|u\|\,\|v\|}:\ u\in V_A,\ v\in V_B\Big\},
  \qquad \sth(C)=\frac{C}{\sqrt{1+C^2}} .
  \label{eq:rhomax}
\end{equation}
\end{definition}

$\rmax$ is the cosine of the smallest angle between $V_A$ and $V_B$: the top singular value of
$f_A^{-1/2}Ff_B^{-1/2}$ restricted to zero-sum vectors. It does not depend on the masses.
$\sth(1)=1/\sqrt2=0.7071$. The theorem says that these two numbers decide the question, in both directions
and for all times.

\begin{theorem}[Entanglement criterion]
\label{thm:criterion}
Let $H=0$ and $C>0$, and let $S_A$, $S_B$ be finite sets of distinct branches.
\begin{enumerate}
\item[(a)] If $\rmax>\sth$, every pure product state with all amplitudes non-zero has a partial transpose
with a negative eigenvalue for all sufficiently small $t>0$. That eigenvalue leaves zero at the rate
\begin{equation}
  \dot\lambda=\frac{G}{\hbar}\min_{q_1,q_2}
  \frac{C m_A^2\ip{q_1}{q_1}+C m_B^2\ip{q_2}{q_2}-2m_Am_B\,\mathrm{Re}\big[(C+i)\ip{q_1}{q_2}\big]}
       {\sum_a|q_1(a)|^2/p_a+\sum_b|q_2(b)|^2/r_b},
  \label{eq:rate}
\end{equation}
the minimum over neutral complex patterns $q_1$ on $S_A$ and $q_2$ on $S_B$, with
$\ip{q_1}{q_2}=\sum_{ab}\bar q_1(a)q_2(b)F(a,b)$ and $\ip{q_1}{q_1}=\sum\bar q_1(a)q_1(a')f_A(a,a')$.
\item[(b)] If $\rmax\leq\sth$, the evolution restricted to $S_A\times S_B$ is a separable operation for
every $t\geq0$: a mixture of products of local completely positive maps. Every separable initial state
stays separable, also when local channels acting within the branch spaces are interleaved.
\item[(c)] Hence the model entangles some product state on $S_A\times S_B$ at some time if and only if it
entangles every full-support pure product state at first order, if and only if $\rmax>\sth$.
\end{enumerate}
\end{theorem}

\begin{proof}[Proof sketch]
(a) Partial transposition, written $T_1$, exchanges $a\leftrightarrow a'$, and $\rho_0^{T_1}$ is a rank-one
projector. For
a vector $\chi$ orthogonal to it put $c=\tilde\Psi^*\chi$ entrywise, $\tilde\Psi=\bar\psi_A\otimes\psi_B$, so
that $\sum c=0$. At first order in $t$ every term of $\Lambda$ that depends on $(a,b)$ alone or on
$(a',b')$ alone drops out of $\langle\chi|\rho_t^{T_1}|\chi\rangle$, and with the marginals
$q_1(a)=\sum_bc(ab)$, $q_2(b)=\sum_ac(ab)$ what remains is the numerator of Eq.~\eqref{eq:rate}. Every pair
of neutral patterns arises, through $c=q_1\otimes r+p\otimes q_2$, which also minimises $\|\chi\|^2$ at
given marginals and gives the denominator. Optimising the phase and the scale of $q_2$, the numerator is
negative for some pair if and only if $|\ip{q_1}{q_2}|^2>\sth^2\ip{q_1}{q_1}\ip{q_2}{q_2}$, that is, if and
only if $\rmax>\sth$; the state is then entangled by the Peres criterion~\cite{Peres1996}.

(b) Choose bases of $V_A$ and $V_B$ that diagonalise the cross form (a singular value decomposition with
singular values $s_i\leq\rmax$) and let $x_i(a)$, $y_i(b)$ be the coordinates of the branches in them. Since
one kernel $F$ enters both the force and the correlated noise, and the local dephasing is the Gram form
used for the whitening,
\begin{equation}
  \begin{split}
  \Lambda&=\sum_i\Lambda_i+(\text{local phases}),\\
  \Lambda_i&=is_i(x_iy_i-x_i'y_i')-\tfrac{C}{2}(x_i-x_i')^2-\tfrac{C}{2}(y_i-y_i')^2
  -Cs_i(x_i-x_i')(y_i-y_i'),
  \end{split}
  \label{eq:pairs}
\end{equation}
with no terms coupling different $i$ (masses absorbed into $g$). Each $\Lambda_i$ is reproduced by random
local phase-and-amplitude multipliers $e^{x_i(\eta_i+i\zeta_i)}$, $e^{y_i(\eta_i'+i\zeta_i')}$ with Gaussian
latent variables, up to a local Schur multiplier with exponent $t\,(C-s_i\sqrt{1+C^2})\,x_ix_i'$. When
$s_i\sqrt{1+C^2}\leq C$ for every $i$ that multiplier is positive semidefinite, hence completely positive,
and $\rho_t$ is an average of products of local completely positive maps applied to $\rho_0$.
Appendix~\ref{app:proofs} gives the covariance and the bookkeeping, in the form of the protocol of
Theorem~\ref{thm:locc}. (c) follows from (a) and (b).
\end{proof}

The criterion depends on the branch sets, $\sigma$, the shapes of the bodies and $C$, not on the masses,
the amplitudes or the time. A pair of patterns $(q_1,q_2)$ that makes the numerator of
Eq.~\eqref{eq:rate} negative is called a \emph{witness}. The threshold is below one because
$|C+i|=\sqrt{1+C^2}>C$. Mode by mode the generator is indefinite (for one Fourier mode the two-by-two
form has determinant $C^2-(1+C^2)=-1$), so separability comes only from the two bodies occupying different
regions.

\begin{remark}[Generality]
\label{rem:general}
The proof uses only that one real cross kernel enters both the Hamiltonian and the correlated noise and that
the local dephasing is the Gram form. Theorem~\ref{thm:criterion} therefore holds for any real cross kernel
$\bar F$ with $\rmax$ replaced by the top singular value of $f_A^{-1/2}\bar Ff_B^{-1/2}$ on neutral vectors,
provided that value is at most one (otherwise the noise is not positive). Theorem~\ref{thm:negativity}
below uses this for $\bar F=\theta F$.
\end{remark}

\begin{remark}[Relation to Wang, Pedernales and Plenio]
\label{rem:wpp}
Each $\Lambda_i$ in Eq.~\eqref{eq:pairs} is a generator of the form treated in Lemma~3
of~\cite{WangPedernalesPlenio2026}, and their condition for $e^{t\Lambda_i}$ to be separable is
$s_i\sqrt{1+C^2}\leq C$ (Appendix~\ref{app:proofs} gives the dictionary). Part (b) therefore also follows
from their lemma applied pair by pair, for one
reason: the canonical decomposition leaves no cross terms between pairs, so $e^{t\Lambda}$ is a product of
separable channels up to a local unitary. For several coupled operators a pairwise condition does not in
general give a joint one (cf.\ their Theorem~1). With an unsmeared force, force and noise have different
kernels, no single decomposition diagonalises both, and the pairwise argument fails for three or more
branches. Necessity is part (a).
\end{remark}

\begin{remark}[The idealisation]
\label{rem:ideal}
Potentials of smeared charges are real-analytic, so the smeared point charges of any open set span the
whole Coulomb space: $\rmax=1$ for any two supports with interior. Every pair of wavefunctions whose
supports have interior is therefore entangled at once, at every separation
(Theorem~\ref{thm:continuum}). The ``if and only if'' of
Theorem~\ref{thm:criterion} is a statement about position-eigenstate branches, the idealisation also used
in~\cite{TrilloNavascues2025,WangPedernalesPlenio2026}. The physical content lies in the rate and the size
of the entanglement, Section~\ref{sec:rate}.
\end{remark}

\subsection{Below the threshold: one round of local operations}
\label{sec:locc}

A separable operation creates no entanglement, but that does not make it something two distant parties
can carry out with local operations and classical communication (LOCC). Below the threshold this
evolution is such a protocol, with a single exchange of messages. Measure time in units of $\hbar/G$ and
absorb the masses into $g$, as in Eq.~\eqref{eq:pairs}; $x_i(a)$, $y_i(b)$ are the canonical coordinates of
the branches, $s_i$ the canonical correlations and $\varphi_A(a)=F(a,b_0)-F(a_0,b_0)$,
$\varphi_B(b)=F(a_0,b)-F(a_0,b_0)$ the local phases of that equation ($a_0$, $b_0$ the reference branches
of Appendix~\ref{app:proofs}), and $X_i=\sum_ax_i(a)|a\rangle\langle a|$, $Y_i=\sum_by_i(b)|b\rangle\langle b|$.

\begin{theorem}[One round of LOCC]
\label{thm:locc}
Let $H=0$ and $C>0$, let $S_A$, $S_B$ be finite sets of distinct branches with $\rmax\leq\sth$, and let
$t>0$. The evolution $\rho_0\mapsto\rho_t$ on $S_A\times S_B$ is equal to the following protocol, with
$v_i=t\,s_i/(2\sqrt{1+C^2})$.
\begin{enumerate}
\item[1.] \emph{Local weak measurements.} $A$ measures its coordinates: the outcome $\eta=(\eta_i)$ is
one real number for each $i$ with $s_i>0$, the Kraus operators are
$M_\eta=\prod_i(2\pi v_i)^{-1/4}\exp\!\big[-\eta_i^2/4v_i+\eta_iX_i-v_iX_i^2\big]$. $B$ does the same with
$Y_i$, independently, with outcome $\eta'$. Coordinates with $s_i=0$ are not measured.
\item[2.] \emph{One exchange.} $A$ sends $\eta$ to $B$, and $B$ sends $\eta'$ to $A$.
\item[3.] \emph{Local unitaries conditioned on both outcomes.} $A$ applies
$\exp\!\big[i\sum_i(C\eta_i+\sqrt{1+C^2}\,\eta_i')X_i\big]$, and $B$ applies
$\exp\!\big[i\sum_i(\sqrt{1+C^2}\,\eta_i+C\eta_i')Y_i\big]$, the sums over the measured coordinates.
\item[4.] \emph{Local dephasing.} $A$ applies $\exp\!\big[i\sum_i\theta_iX_i\big]$ with independent
Gaussian $\theta_i$ of mean zero and variance $t\,(C-s_i\sqrt{1+C^2})$, which it discards; $B$ likewise
with $Y_i$.
\item[5.] \emph{Fixed local unitaries.} $A$ applies
$\exp\!\big[it\varphi_A-it\sum_i\tfrac{Cs_i}{2\sqrt{1+C^2}}X_i^2\big]$ with
$\varphi_A=\sum_a\varphi_A(a)|a\rangle\langle a|$, and $B$ the same with $\varphi_B$ and $Y_i$.
\end{enumerate}
The Kraus operators factorise over $i$ (the $X_i$ commute and are measured jointly) and the outcomes are
real numbers: the protocol is LOCC with a continuous outcome space, one simultaneous exchange in each
direction, and protocols with finitely many outcomes, obtained by binning $\eta$ and $\eta'$, converge
to it.
\end{theorem}

For this model, then, ``entangling'' and ``not LOCC'' coincide: there is no regime in which the dynamics
creates no entanglement and yet needs non-local resources. The variances in step~4 are non-negative
exactly when $\rmax\leq\sth$. Above the threshold the same algebra holds with a negative variance for the
first pair; the corresponding map is not completely positive and the construction fails, as it must by
Theorem~\ref{thm:criterion}(a). Appendix~\ref{app:proofs} gives the proof, which is also the proof of
Theorem~\ref{thm:criterion}(b): each term of an LOCC protocol is a product of local completely positive
maps. In step~3 the kick that $A$ receives for $B$'s outcome is the force; the kick for its own outcome
is what brings the cost of the protocol down to the separability threshold.

\begin{remark}[Relation to earlier work on local protocols]
\label{rem:locc}
Wang, Pedernales and Plenio give, next to the separability condition of Remark~\ref{rem:wpp}, a stricter
condition under which their pair generator is realised by measurement and feedback, hence by LOCC; for
the pairs of Eq.~\eqref{eq:pairs} it reads $s_i\leq C/(1+C)$. They state that
between the two conditions the generator ``is not known to be LOCC or not''~\cite{WangPedernalesPlenio2026}.
Theorem~\ref{thm:locc} closes this gap, for the pairs of the model and, with the same construction, for
their pair generator with arbitrary rates (Appendix~\ref{app:proofs}). The step that closes it is that each
party's unitary depends also on its own record, equivalently that the imprecision and the back-action of
each local detector are correlated. This is the resource of the local-record regime with general local
correlations of Miki, Li, Ma, Liu and Chen, whose determinant bound on the joint force noise of that class
has the same form as the threshold~\cite{MikiLiMaLiuChen2026}; that every non-entangling dynamics of the
pair generator is reached within the class is not stated there, though the bound is described as equivalent
to the no-entanglement bound of local classical channels. Applied over successive short intervals, the
protocol of Theorem~\ref{thm:locc} is a continuous measurement with feedback, the form in which
\cite{WangPedernalesPlenio2026} realise LOCC. Fabiano, Fujita, Matsumura and Carney give
the general minimal-noise condition that a time-local, Galilean-invariant model reproducing the Newtonian interaction must
meet in order not to entangle~\cite{FabianoFujitaMatsumuraCarney2026}. The two-qubit generator of Braccini
\emph{et al.}~\cite{BracciniPanellaSerafiniBoseOppenheim2026} is of the pair form for any noise kernel, so
wherever their no-entanglement condition holds the dynamics is one round of LOCC. In two-branch language, at $C=1$:
long transversal superpositions meet the measurement-and-feedback condition $s\leq C/(1+C)$
of~\cite{WangPedernalesPlenio2026} only beyond $3.50\,\sigma$, the
model stops entangling parallel superpositions at $2.21\,\sigma$ (Theorem~\ref{thm:parallel}), and by
Theorem~\ref{thm:locc} it is LOCC from $2.21\,\sigma$ on.
\end{remark}

\section{Two-branch states, and why many branches have no critical distance}
\label{sec:twobranch}

\subsection{The published distances as special cases}

With two branches per body each space of patterns is a single dipole, and the canonical correlation is the
cosine between the two dipoles. For $S_A=\{a_1,a_2\}$, $S_B=\{b_1,b_2\}$, Eq.~\eqref{eq:rhomax} is
\begin{equation}
  s=\frac{|f(a_1b_1)+f(a_2b_2)-f(a_1b_2)-f(a_2b_1)|}{2\sqrt{D(L_A)D(L_B)}},\qquad D(L)=f_0-f(L),
  \label{eq:twobranch}
\end{equation}
with $L_A=|a_1-a_2|$, $L_B=|b_1-b_2|$ and $f(xy)=f(|x-y|)$ (point masses). The cosine depends on how the
dipoles are placed, so a critical distance belongs to a geometry and not to the model. Four limiting
families have closed forms (Table~\ref{tab:twobranch}, Fig.~\ref{fig:twobranch}): superpositions of length
$L\to0$ along the line joining the bodies (collinear); superpositions perpendicular to that line
(transversal), for $L\to0$ and for $L\to\infty$; and a vanishing superposition of $A$ midway between two
branches of $B$, each at distance $d$ (straddle). At their critical distances the collinear and straddle limits ($L\to0$)
and the transversal limit $L\to\infty$ are the suprema of $s$ over $L$ in their families, approached and not
attained; $s$ is not monotone in $L$ for the collinear and straddle families. In the transversal family $s$
increases with $L$, so the $L\to0$ value is an infimum: below $1.547\,\sigma$ every transversal pair is
entangled, between $1.547\,\sigma$ and $2.211\,\sigma$ only those with $L$ above a $d$-dependent length
($L>2.12\,\sigma$ at $d=1.6\,\sigma$). Setting the limits equal to $\sth$ reproduces the two distances
of~\cite{TrilloNavascues2025} and adds two. For every $C\geq1$ the straddle family has the largest critical
distance of the four (Table~\ref{tab:Cdep} gives the dependence on $C$).

\begin{table}[h]
\centering
\caption{The four limiting two-branch families: the limit of the correlation $s$, with
$\kappa_0=-f''(0)=1/(6\sqrt{\pi}\,\sigma^3)$ and $f(d)/f_0=\sqrt{\pi}\,\sigma\operatorname{erf}(d/2\sigma)/d$,
and the critical distance at $C=1$, where the limit equals $\sth(1)$; $d$ is the closest approach.}
\label{tab:twobranch}
\begin{tabular}{llc}
\toprule
family & limit of $s$ & critical $d/\sigma$\\
\midrule
collinear, $L\to0$~\cite{TrilloNavascues2025} & $|f''(d)|/\kappa_0$ & 0.850872\\
transversal, $L\to0$ (infimum over $L$) & $|f'(d)/d|/\kappa_0$ & 1.547134\\
transversal, $L\to\infty$~\cite{TrilloNavascues2025} & $f(d)/f_0$ & 2.210928\\
straddle & $\sqrt2|f'(d)|/\sqrt{\kappa_0(f_0-f(2d))}$ & 2.738073\\
\bottomrule
\end{tabular}
\end{table}

\begin{figure}[t]
\centering
\includegraphics[width=0.64\textwidth]{fig-twobranch.pdf}
\caption{Canonical correlation of the four limiting two-branch families against the separation, with the
thresholds $\sth(1)$ and $\sth(2)$; dots mark the critical distances at $C=1$. In the shaded region
($d\geq2.75\,\sigma$ at slab separation) no two-branch state of any geometry is entangled at $C\geq1$
(Proposition~\ref{prop:ceilings}).}
\label{fig:twobranch}
\end{figure}

Most designs give both masses the same superposition, translated; the design of~\cite{Bose2017} is one.
For this parallel class the transversal limit is the supremum.

\begin{theorem}[Parallel superpositions]
\label{thm:parallel}
Let $S_A=\{a,a+w\}$ and $S_B=\{a+r,a+r+w\}$ for arbitrary vectors $w$, $r$, and let $d$ be the closest
approach. Then
\begin{equation}
  s\leq\max\big(f(d)/f_0,\;c_*\big),\qquad c_*=\Lambda_+L_{1/2}^2/f_0\approx0.635,
  \label{eq:parallel}
\end{equation}
where $\Lambda_+=\max f''$ and $f(L_{1/2})=f_0/2$ (values in Table~\ref{tab:constants}). For every $C$ with
$\sth(C)\geq c_*$, in particular every $C\geq1$, no parallel two-branch state with closest approach
$d\geq d_*(C)$ is entangled, where $f(d_*)/f_0=\sth(C)$ ($d_*=2.21\,\sigma$ at $C=1$); for every
$d<d_*(C)$ some are.
\end{theorem}

Within the parallel class, then, the model entangles at $C=1$ only below $2.21\,\sigma$, a supremum that
long transversal superpositions approach and no state attains. The proof
(Appendix~\ref{app:bounds}) uses that $h(x)=f(\sqrt x)$ is a mixture of decaying exponentials, hence convex
and log-convex. For arbitrary two-branch geometries we have only computer-assisted ceilings.

\begin{proposition}[Two-branch ceilings]
\label{prop:ceilings}
For every $C\geq1$ no two-branch state is entangled by the model at slab separation $d\geq2.75\,\sigma$
(the branches of $A$ and $B$ on opposite sides of a plane, at normal distance $\geq d$), nor at closest
approach $d\geq3.78\,\sigma$.
\end{proposition}

The inequalities that bound $s$ are proven; the final maximisation over the two splittings is a
floating-point evaluation without interval arithmetic, with a margin of $0.36\%$ below $1/\sqrt2$
(Appendix~\ref{app:bounds}). A numerical search over all two-branch geometries found nothing above the
closed forms of Table~\ref{tab:twobranch}; we have not proven these to be the suprema. So at $C=1$ the
largest two-branch distance lies between $2.21\,\sigma$ and $2.75\,\sigma$ at slab separation, between
$2.74\,\sigma$ and $3.78\,\sigma$ at closest approach, and equals $2.21\,\sigma$ within the parallel class.

\subsection{Many branches: no critical distance}

With many branches the condenser argument of Section~\ref{sec:idea} becomes a theorem: sheets of branches
that are wide compared with the gap exceed any threshold below one.

\begin{theorem}[No critical distance]
\label{thm:nodistance}
For every $d>0$ and every $C<\infty$ there are finite branch sets at slab separation $d$ with
$\rmax>\sth$. For uniform coaxial discs of radius $a$ at gap $d$, each carrying a continuous uniform charge
(or a point-branch lattice in the limit of spacing $\ll d$), each body carrying in addition a far copy of
its disc, the far copies facing each other at gap $d$,
\begin{equation}
  \rmax\geq\operatorname{erf}(d/2\sigma)\Big(1-\frac{3\pi d}{8a}\Big),
  \label{eq:discbound}
\end{equation}
so the model entangles such states once $a/d>(3\pi/8)/\big(1-\sth/\operatorname{erf}(d/2\sigma)\big)$,
which is $4.02$ at $C=1$ and $d\gg\sigma$. Sparse lattices can fall below~\eqref{eq:discbound}.
\end{theorem}

The condition is on the extent of the coherent superposition in units of the gap, not on $d/\sigma$. The
far copy is a second disc of branches, far from both near discs, on which the pattern has the opposite
sign; the copy of $B$ is the copy of $A$ translated by $d$ along the normal, so the two copies face each
other at the same gap. It makes the pattern neutral without changing the correlation, and it means that the coherent extent
of the state is really the distance to the copy (Section~\ref{sec:extent} gives the sharp extent law, also
for a single sheet). Since $\rmax=1$ for every pair of open supports
(Remark~\ref{rem:ideal}), the absence of a critical distance is not by itself a physical prediction. What
matters is how much entanglement the model can produce, and how fast.

\section{The entangling rate against the model's own dephasing}
\label{sec:rate}

\subsection{The first-order rate}

For equal masses write the rate~\eqref{eq:rate} in units of the Newtonian rate,
$\dot\lambda=-\kappa\,Gm^2/(\hbar d)$, with $d$ the separation and $\kappa\geq0$ dimensionless.
Eq.~\eqref{eq:rate} is also the initial rate when a local Hamiltonian is
present~\cite{TrilloNavascues2025}. The constant $\kappa$ is bounded, because the coupling, of weight
$\sqrt{1+C^2}$, must first pay for the dephasing of its own witness, of weight $C$.

\begin{theorem}[Rate bounds]
\label{thm:ratebounds}
Let $\theta=\min(1,\sth/\rmax)$.
\begin{enumerate}
\item[(i)] For every product state with closest approach $d$ and every $\sigma$,
$\kappa\leq(1-\theta)\sqrt{1+C^2}\,d f(d)\leq\sqrt{1+C^2}-C$.
\item[(ii)] For supports separated by a slab of width $d$, with the Coulomb kernel ($\sigma\to0$),
\begin{equation}
  \kappa\leq B(C)=\sqrt{1+C^2}-C-C\ln\frac{\sqrt{1+C^2}}{C},
  \label{eq:BC}
\end{equation}
which is $0.068$ at $C=1$ and falls as $1/(8C^3)$ for $C\to\infty$. For planar supports at finite $\sigma$
the corresponding bound is larger (Appendix~\ref{app:values}), so~\eqref{eq:BC} is a statement for
$\sigma\ll d$.
\end{enumerate}
\end{theorem}

The entangling rate is therefore a fraction of the Newtonian rate for every state, and a few per cent of
it for slab-separated states at $\sigma\ll d$. Explicit states show how much of the bound can be reached.
Give each mass an equal superposition of a planar sheet and a far copy of it, the two sheets facing each
other at gap $d$ and the two far copies likewise, in the formal limits $\sigma\to0$ and zero thickness. A Gaussian sheet of the best width
has $\kappa_G=0.027$ at $C=1$ (Eq.~\eqref{eq:kappaG} in Appendix~\ref{app:bounds}). Optimising the
profile of the sheet over positive radial densities on a disc gives $\kappa_*=0.027747$, approached on a
disc of radius $7.390\,d$ by a dome that vanishes at the edge like a square root
(Appendix~\ref{app:values}); the Gaussian sheet is within $2.3\%$ of it. So at $C=1$ and
$\sigma\ll d$ the best rate constant of slab-separated states lies between $0.0277$ and $0.068$, and we
conjecture that the lower value is the supremum. The lower
end is a value for one family of witnesses, in limits we do not control; at finite $d/\sigma$ smearing
raises both ends by corrections of first order in $\sigma/d$.

\subsection{The ratio to the dephasing rate}

The entangling rate has to be compared with the rate at which the same dynamics destroys the
superpositions it acts on. The coherence between two branches $a$, $a'$ of one body decays at the
Di\'{o}si--Penrose rate $C\,Gm^2[f(0)-f(|a-a'|)]/\hbar$. Because the body is rigid and only its centre is
delocalised, this saturates for $|a-a'|$ larger than a few $\seff$:
\begin{equation}
  \Gsat=\frac{C\,Gm^2K_0}{\hbar},\qquad K_0=\frac{1}{\sqrt\pi\,\seff},
  \label{eq:Gsat}
\end{equation}
with $\seff=\sigma$ for point masses and $K_0=6/(5R)$, $\seff=5R/(6\sqrt\pi)=0.470\,R$, for uniform spheres of
radius $R\gg\sigma$. A wide superposition does not dephase faster per pair. For extended bodies
Theorem~\ref{thm:criterion} and the bounds of this section hold verbatim with $f$ replaced by the Coulomb
energy $K(r)$ of two smeared bodies, which for $\sigma\ll R$ is $1/r$ beyond contact; at large separation
only the self-term $K_0$ changes, and the radius takes the place of $\sigma$ however small $\sigma$ is. With
$\Gent=|\dot\lambda|=\kappa\,Gm^2/(\hbar d)$,
\begin{equation}
  \Rr\equiv\frac{\Gent}{\Gsat}=\frac{\kappa}{CK_0d}=\frac{\sqrt\pi\,\kappa}{C}\,\frac{\seff}{d}.
  \label{eq:ratio}
\end{equation}
This is an identity, and its bounds are those of Theorem~\ref{thm:ratebounds}: the Newtonian rate falls as
$1/d$ while the dephasing rate is fixed by the size of the body, and $\kappa$ is small. At $C=1$ the ratio
is at most $0.12\,\seff/d$ for slab-separated supports to leading order in $\sigma/d$ ($0.13$ at
$d=10\,\sigma$ and $0.18$ at $d=3\,\sigma$ for planar supports; for other slab-separated supports at
finite $\sigma$ we have only the ceiling $0.73\,\seff/d$ of Theorem~\ref{thm:ratebounds}(i), which for
uniform spheres of radius $R\gg\sigma$ at closest approach $d\geq2R$ is $0.17$), and the best
state known reaches
$0.0492\,\seff/d$; at large $C$, $\Rr\leq(\sqrt\pi/8C^4)\,\seff/d$ (Fig.~\ref{fig:rate};
Table~\ref{tab:ratio} gives the dependence on $C$). As a function of the extent, $\Rr$ vanishes below a
threshold, peaks near an extent of a few gaps, and falls off like gap over extent beyond: a wider sheet is
not better.

\begin{figure}[t]
\centering
\includegraphics[width=0.64\textwidth]{fig-rate.pdf}
\caption{Entangling rate over single-body dephasing rate, in units of $\seff/d$, at $C=1$, for a Gaussian
sheet of rms width $b$ and a uniform disc of radius $a$ (each with a far copy, $\sigma\to0$), against the
extent in units of the gap. The dashed line is the ceiling~\eqref{eq:BC} for all slab-separated states.}
\label{fig:rate}
\end{figure}

The same dephasing is already inside the criterion, divided by the number of branches. The first term
of the numerator of~\eqref{eq:rate} is the Di\'{o}si--Penrose dephasing rate of the collective coherence
that the witness reads. For a smooth pattern over $n$ point-like branches its point self-energies $f_0\sum|q(a)|^2$ are
diluted as $1/n$, and to leading order the criterion $\rmax>\sth$ reads $n\,\Rr_{\rm coll}>1$, where
$n\Rr_{\rm coll}\equiv\xi=-\mu_{\min}/(Cf_0)$, with $\mu_{\min}$ the lowest eigenvalue of
$Cf^\circ-\sqrt{1+C^2}\,F$ on the branch patch ($f^\circ$ the self-kernel $f_A$ with its diagonal $f_0$ removed,
$F$ the cross kernel, unit-normalised patterns).

\subsection{The extent law: how wide the superposition must be}
\label{sec:extent}

For sheets the criterion is the electrostatics of a plate condenser. For coaxial discs of radius $a$ at gap
$d\gg\sigma$, each with a
far copy, the copies facing each other at the same gap, the criterion becomes scale-free (formal limit $\sigma\to0$, zero thickness). Writing the Hankel
transform of an axisymmetric charge as an Abel transform, $\hat q(k)=\int_0^1g(t)\cos(kt)\,dt$, turns the
canonical correlation into the top eigenvalue of Love's operator for the circular plate
condenser~\cite{Love1949},
\begin{equation}
  (T_\delta g)(t)=\frac1\pi\int_{-1}^{1}\frac{\delta\,g(s)}{\delta^2+(t-s)^2}\,ds,\qquad\delta=d/a,
  \label{eq:love}
\end{equation}
and the criterion is $\lambda_{\max}(T_{d/a})>\sth$ (Appendix~\ref{app:bounds}, which also gives the
condition~\eqref{eq:Phi} for the uniform pattern alone to be a witness). At $C=1$ the coherent
diameter must exceed about $5.5$ gaps, with the far copy. On a single connected sheet the best pattern
found is dipolar and needs a diameter of $14.8$ gaps. The required extent grows like $C^2$ at large $C$. In
a lattice with spacing larger than $\sigma$, the hexagonal and disc-shaped patches we examined reach the
threshold with $10$--$15\,d/\sigma$ point-like branches per mass at $d=12$--$24\,\sigma$; we have not shown a
lower bound. The thresholds, computed by converged Nystr\"om discretisation
of~\eqref{eq:love}, are in Table~\ref{tab:Cdep}, and the lattice counts in Appendix~\ref{app:values}.

\subsection{The size of the entanglement}
\label{sec:negativity}

The rate bounds limit how fast entanglement starts. The next theorem limits how large it becomes. Below,
the negativity is $|\lambda_{\min}(\rho_t^{T_1})|$, the quantity plotted in~\cite{TrilloNavascues2025}.

\begin{theorem}[Negativity bound]
\label{thm:negativity}
For $H=0$, equal masses, any product state with weights $p$, $r$ on finite branch sets, $\theta$ as in
Theorem~\ref{thm:ratebounds}, and all $t'=Gm^2t/(\hbar\sigma)\geq0$ (lengths in units of $\sigma$),
\begin{equation}
  |\lambda_{\min}(\rho_t^{T_1})|\leq(1-\theta)\,t'\Big\{\sum p_ap_{a'}r_br_{b'}\,(C^2\delta^2+\epsilon^2)\,
  e^{-2t'C\,(D_A+D_B+\min(\theta\delta,\delta))}\Big\}^{1/2},
  \label{eq:negbound}
\end{equation}
the sum over all $a,a',b,b'$, with $\epsilon=F(a,b)-F(a',b')$. If the branches of each mass are at least
$\ell$ apart, $D_\ell=f_0-f(\ell)>f(d)$ and $C\geq1/\sqrt3$, then
$\sup_t|\lambda_{\min}|\leq(1-\theta)(f(d)/e)\big[1/(D_\ell-f(d))+\sqrt{\sum p^2+\sum r^2}/(CD_\ell)\big]$; for
$\ell,d\gg\sigma$ and many branches this is at most $(\sqrt\pi/e)(1-\sth)\,\sigma/d$, which is
$0.19\,\sigma/d$ at $C=1$.
\end{theorem}

For many branches more than a few $\sigma$ apart the entanglement is thus at most of order $\sigma/d$ at
all times, whatever the state. The proof (Appendix~\ref{app:bounds}) compares the model with a copy of
itself whose cross kernel is weakened to $\theta F$, which is separable by Remark~\ref{rem:general}. For
states with structure below $\sigma$ the sum~\eqref{eq:negbound} has to be evaluated as it stands, and a
$\sigma/d$ bound for all product states is not proven.

\emph{A leading-order law.} The bound lies well above what explicit states reach. Expanding the exact
matrix elements to first order in the cross kernel, with the local dephasing kept exactly, gives an
estimate of the actual size. For $n$
branches per mass with uniform weights it is $n\lambda_{\min}\simeq e^{-2\tau}[e^\tau-1-\xi\tau]$ up to
terms of relative order $1/n$, with $\tau=\Gsat t$ and $\xi=n\Rr_{\rm coll}$ the quantity whose exceeding
one is the criterion. The factor $e^{-2\tau}$ is the survival of one coherence on each body, $e^\tau-1$ the
mixedness the dephasing creates in the witness subspace, $-\xi\tau$ the entangling term. For $\xi\gg1$,
\begin{equation}
  \lambda_{\min}(t)\simeq-\Gent\,t\,e^{-2\Gsat t},\qquad
  \max_t|\lambda_{\min}|\simeq\frac{\Rr}{2e}=\frac{\sqrt\pi}{2e}\,\frac{\kappa}{C}\,\frac{\seff}{d}
  \quad\text{at}\quad t_*=\frac{1}{2\Gsat}.
  \label{eq:law}
\end{equation}
The entanglement is what the entangling rate can build in half a dephasing time, so ``negativity of order
$10^{-2}\,\seff/d$'', the value for Gaussian sheets at $C=1$, is the statement that the entangling rate is
a fraction of the dephasing rate, not an extra suppression. The law is derived; its error is not bounded.
At $C=1$ its finite-$\xi$ form agrees to a few per cent with exact partial transposes of uniform lattice
sheets at separations of $4\,\sigma$ and $6\,\sigma$; at $C=2$ it overestimates the peak.

One explicit state shows both halves of the result (Appendix~\ref{app:values}). A sheet state with 38
branches per mass at slab separation $3.52\,\sigma$, beyond the two-branch ceiling of
Proposition~\ref{prop:ceilings}, is entangled, with an exact peak negativity of order $10^{-3}$, against
$0.41$ for unitary Newtonian gravity on the same state.

\section{The Bose \emph{et al.}\ design and the inference from an observation}
\label{sec:experiments}

\subsection{What the model predicts for the design}

In the design of~\cite{Bose2017} the branches of $A$ sit at $0$ and $250~\mu$m, those of $B$ at $450$ and
$700~\mu$m, collinear, with closest approach $d=200~\mu$m and $m=10^{-14}$~kg (a diamond sphere of radius
$R=0.879~\mu$m). This is a parallel two-branch configuration, so by Theorem~\ref{thm:parallel} the model
can entangle it only if $\sigma$ is comparable to the separation. Eq.~\eqref{eq:twobranch} gives the exact
condition: $\sigma>524~\mu$m at $C=1$, and more at larger $C$ (Table~\ref{tab:Cdep}). With such a $\sigma$
the model's force is no longer Newtonian at laboratory distances: at $\sigma=524~\mu$m the smeared force
between two point masses $1$~mm apart is $0.39$ of its Newtonian value. Torsion-balance tests find the
inverse-square law intact down to tens of micrometres~\cite{Lee2020}, which Aspelmeyer reads as
$\sigma\lesssim50~\mu$m~\cite{Aspelmeyer2026}, but a bound on $\sigma$ from such
data needs a model of the apparatus; the analysis of~\cite{BracciniPanellaSerafiniBoseOppenheim2026}
gives $\sigma\lesssim1.7$~mm from existing short-range experiments, which does not yet exclude
$524~\mu$m, and shows that a force measurement at the separation of the experiment, accurate to tens of
per cent, would. From below, searches for the radiation that the Markovian model predicts give
$\sigma>4.5$~\AA\ at $C=1$ and $95\%$ confidence~\cite{XENONnT2026}, improving on the first such bound~\cite{Donadi2021}. Other two-branch
geometries at the same closest approach lower the threshold on $\sigma$ only to some tens of micrometres
(Appendix~\ref{app:values}).

Many-branch states at the same separation can be entangled for any $\sigma$, but only at the rates of
Section~\ref{sec:rate}. For $\sigma\ll R$ and $C=1$ each body dephases at $\Gsat=86~\mathrm{s}^{-1}$, while
the best Gaussian sheet entangles at $\Gent=8.6\times10^{-3}~\mathrm{s}^{-1}$: the superposition is lost
about ten thousand times faster than entanglement builds up. By the law~\eqref{eq:law} the negativity then
peaks at order $10^{-5}$, half a dephasing time after preparation (Appendix~\ref{app:values}).

\subsection{What an observed entanglement excludes}

An observed entanglement can still exclude the model, through the geometry of the state or the size and
time course of the signal, but not through the separation alone.

\emph{Remains true.} (i) Two-branch states with ideal branches are not entangled by the model at any time
unless the separation is comparable to $\sigma$: at $C=1$, below $2.21\,\sigma$ for parallel superpositions
(Theorem~\ref{thm:parallel}) and below $2.75\,\sigma$ at slab separation for any two-branch geometry
(Proposition~\ref{prop:ceilings}, computer-assisted). For the design above, with ideal branches, a positive
result of the expected size excludes the model for every $\sigma$ below $524~\mu$m. (ii) For any
state of many branches that are more than a few $\sigma$ apart, the negativity at $C=1$ stays below
$0.19\,\seff/d$ when the branch spacing and $d$ are much larger than $\sigma$ (the proven bound is $0.23\,\sigma/d$ at $d=10\,\sigma$ and
$0.43\,\sigma/d$ at $d=3\,\sigma$; Theorem~\ref{thm:negativity}), against about $0.4$ for unitary gravity. An entanglement signal of
the size the quantum prediction gives, or one that oscillates or persists beyond a few dephasing times
$1/\Gsat$, is incompatible with the model. (iii) Before entanglement is at issue, the survival of each
body's superposition over the experiment already tests the model, as does the momentum diffusion that
any classical mediation implies~\cite{AngeliEtAl2025}.

\emph{No longer true.} (i) ``The Di\'{o}si--Penrose dynamics cannot entangle masses further apart than
$0.85\,\sigma$ (or $2.21\,\sigma$)'', read as a statement about the model. It is a statement about
particular two-branch geometries. The same applies to ``the dynamics is separability-preserving for
$d\gg\sigma$''.
(ii) The geometry-free inference ``any entanglement detected beyond $2.2\,\sigma$ falsifies the model,
whatever the state and whatever its size''.

\emph{Not decided.} For wavepackets of finite width the criterion is degenerate (Remark~\ref{rem:ideal}):
every such state is entangled at once, and beyond the quadratic approximation of
Section~\ref{sec:discussion} we give no bound on how much. The design therefore excludes the
model for a result of the expected size, not for any positive result.

\section{Scope and discussion}
\label{sec:discussion}

\emph{Position-eigenstate branches.} Theorem~\ref{thm:criterion} is exact for branches that are position
eigenstates. For wavefunctions whose support has interior the yes/no question has no content
(Remark~\ref{rem:ideal}); Theorem~\ref{thm:continuum} gives the entangling direction, with the
rate~\eqref{eq:rate} in integral form. The negativity bound~\eqref{eq:negbound} is proven for finite branch
sets only; we give none in terms of the packet width.

\emph{The kinetic term.} All results are for $H=0$. The initial rate~\eqref{eq:rate} and the bounds of
Theorem~\ref{thm:ratebounds} are unchanged by any local Hamiltonian defined on the initial state, and local
Hamiltonians acting within a finite set of sites cannot make a sub-threshold region entangling
(Theorem~\ref{thm:criterion}(b)). Free packets acquire full support at once, so no state remains below
threshold, and the negativity bound has not been extended to them. One case can be solved. In the quadratic
approximation about the mean positions, a Gaussian product state of two packets narrow compared with
$\sigma$ becomes entangled if and only if $s>\sth$, with $s$ the $L\to0$ entry of
Table~\ref{tab:twobranch} for the direction of displacement, $|f''(d)|/\kappa_0$ along the separation and
$|f'(d)/d|/\kappa_0$ across it, for any mass, trap frequency and width. The reason is that to this order the generator is the pair
generator of Eq.~\eqref{eq:pairs} in the displacements, with this $s$: below threshold it is one round of
LOCC (Theorem~\ref{thm:locc}), which local Hamiltonians cannot make entangling, and above it the initial
rate, on which local Hamiltonians do not act, is positive. A packet in three dimensions has
both, so at $C=1$ the threshold is $1.547\,\sigma$. With the positions frozen the logarithmic negativity
rises monotonically to $\ln[s/(C\sqrt{1-s^2})]$, a value independent of $G$, which sets only the time
scale; a continuous packet keeps coherence at ever smaller scales, where two branches at a fixed spacing
do not. With a kinetic term or a trap the criterion is the same but the time course is not: it depends on
the spreading of the packets, on the trap, and on the tidal part of the mutual attraction, and we do not
give it. Outside the quadratic approximation, beyond the threshold, the effect is suppressed by powers of
the squared ratio of packet width to $\sigma$.

\emph{Preparation.} Every result assumes the product state exists at $t=0$. The same dephasing acts while
it is made: a superposition over some $10$--$15\,d/\sigma$ positions in the lattice patches examined, more
than five gaps across, must
be made in a time short compared with $1/\Gsat$ ($11.6$~ms for the mass above).

\emph{Superpositions smaller than $\sigma$.} The rate ratio~\eqref{eq:ratio}, the $\sigma/d$ bounds and the
law~\eqref{eq:law} assume branches further apart than $\seff$, which dephase at $\Gsat$. Figure~3
of~\cite{TrilloNavascues2025} is in the other regime: superposition size $L=23~\mu$m, $d=24~\mu$m,
$m=10^{-15}$~kg and $\sigma=50$--$250~\mu$m, so that $L,d<\sigma$. Theorem~\ref{thm:criterion}, the rate
bound of Theorem~\ref{thm:ratebounds}(i) and the bound~\eqref{eq:negbound} hold there exactly. At $C=1$ the
pair of branches dephases at $\Gamma_L=Gm^2[f_0-f(L)]/\hbar$, with
$1/\Gamma_L\simeq(12\,\sigma^2/L^2)/\Gsat$; for collinear superpositions at this closest approach the entanglement peaks at half to two thirds of that time and lasts from $8$~h
at $\sigma=75~\mu$m to $23$~days at $\sigma=250~\mu$m, and it is not small, because $d<\sigma$.

\emph{What is numerical.} The critical distances, the constants $\Lambda_+$, $L_{1/2}$, the extent
thresholds and the rate constants are roots and maxima of explicit one-dimensional functions, or top
eigenvalues of converged discretisations of Love's operator (Appendix~\ref{app:values}).
Proposition~\ref{prop:ceilings} is computer-assisted, in floating point, without interval arithmetic. That
the closed forms of Table~\ref{tab:twobranch} are the two-branch suprema over all geometries rests on
numerical search. That the dome of Appendix~\ref{app:values} is optimal among positive radial densities
is numerical. On discs, the optimality of the axisymmetric sector and of the dipolar pattern on a
single disc is numerical. The leading-order law~\eqref{eq:law} is derived without an error bound and was
compared with exact partial transposes of lattice sheets only.

\emph{Formal verification.} The criterion has been checked in the Lean~4 proof assistant (version 4.35)
with the Mathlib library, using only the three standard axioms, in this form. The evolution is taken as the
entrywise multiplier~\eqref{eq:solution}--\eqref{eq:Lambda}, with branch vectors $g_a$, $g_b$ in a
finite-dimensional real inner product space in place of the Coulomb form, and $C>0$; a matrix is called
separable if it is a finite non-negative combination of Kronecker products of positive semidefinite
matrices. Then for any finite branch sets and any product state with non-zero complex amplitudes, the
evolved state is separable at all times if and only if
$\ip{u}{v}^2(1+C^2)\leq C^2\|u\|^2\|v\|^2$ on $V_A\times V_B$, and under the same inequality every
separable state stays separable. The rate~\eqref{eq:rate}, the bounds of Sections~\ref{sec:twobranch}
and~\ref{sec:rate} and Theorem~\ref{thm:locc} are not formalised. The formalisation is public, at
\url{https://github.com/marcoloco23/dp-entanglement-lean} (commit \texttt{097fb12}); the main theorem is
\texttt{Canonical.isSeparable\_forall\_iff}.

\emph{Also open.} Separability after the negative eigenvalue has returned to zero; whether the rate constant
$0.0277$ of the optimised sheet is the supremum at $C=1$ (the proven ceiling is $0.068$); non-planar
supports; noise kernels other than the Newtonian one, and smearing profiles other than the Gaussian, the
profile being a choice~\cite{Piccione2026}; $C<1$, which is not a classical model; the unsmeared-force variant, which is not a
measurement-and-feedback model and to which the pair decomposition does not apply.

\emph{Discussion.} The Di\'{o}si--Penrose model is a classical channel with a definite structure: one kernel
in force and noise, and a local dephasing equal to the Gram form of that kernel. That structure gives an
exact criterion, a canonical correlation against $C/\sqrt{1+C^2}$, which answers the question
of~\cite{TrilloNavascues2025}. The model can in principle produce entanglement at any separation, with
many branches spread coherently over several times the separation. Its generator is not
separability-preserving at any distance: on the full state space the evolution is not a
local-operations-and-classical-communication channel, while restricted to branch sets with
$\rmax\leq\sth$ it is one (Theorem~\ref{thm:locc}); a critical distance is a property of a two-branch geometry, not of the model. But it produces
entanglement at a rate of order $\seff/d$ times the rate at which it destroys the superposition itself,
and for branches more than a few $\sigma$ apart the entanglement never exceeds a fraction of order
$\seff/d$ of what unitary gravity gives. For entanglement-witness experiments the discriminants are the
size and time course of the signal and, before them, the survival of the single-body superposition. The
separation alone discriminates only for two-branch states.

\appendix
\section{Proof of the separable half, and wavefunctions}
\label{app:proofs}

\paragraph{Proof of Theorem~\ref{thm:criterion}(b) and of Theorem~\ref{thm:locc}.} We construct the
protocol of Theorem~\ref{thm:locc} and show that it reproduces $\rho_t$; part (b) of
Theorem~\ref{thm:criterion} follows, because every term of a protocol of local operations and classical
communication is a product of local completely positive maps. Absorb the masses into $g$ and write $t$ for
$Gt/\hbar$.

\emph{Canonical coordinates.} Choose orthonormal bases $e_i$ of
$V_A$ and $e_i'$ of $V_B$ with $\ip{e_i}{e_j'}=s_i\delta_{ij}$ (singular value decomposition; $s_1=\rmax$,
$s_i=0$ beyond the smaller rank). Fix reference branches $a_0$, $b_0$ and put
$x_i(a)=\ip{e_i}{g_a-g_{a_0}}$, $y_i(b)=\ip{e_i'}{g_b-g_{b_0}}$. Since the $g_a-g_{a'}$ lie in $V_A$,
\begin{equation}
  D_A=\tfrac12\sum_i\big(x_i(a)-x_i(a')\big)^2,\qquad
  \delta=\sum_is_i\big(x_i(a)-x_i(a')\big)\big(y_i(b)-y_i(b')\big),
\end{equation}
and $F(a,b)=\sum_is_ix_i(a)y_i(b)+\varphi_A(a)+\varphi_B(b)+\text{const}$. Hence
$\Lambda=\sum_i\Lambda_i+i[\varphi_A(a)-\varphi_A(a')]+i[\varphi_B(b)-\varphi_B(b')]$ with $\Lambda_i$ as in
Eq.~\eqref{eq:pairs}. The evolution multiplies $\rho_0(ab,a'b')$ by $e^{t\Lambda}$, which is the product of
the factors $e^{t\Lambda_i}$ and of the phases $e^{it\varphi_A(a)}\,e^{-it\varphi_A(a')}$ and the same for
$B$. The phases are the unitaries $e^{it\varphi_A}$, $e^{it\varphi_B}$ of step~5. All operations below are
diagonal in the branch basis, so they multiply matrix elements, commute, and can be given for one $i$ at a
time, with independent Gaussian variables for different $i$ in the reference law used below (the outcomes
as they occur are not independent). Fix $i$ and write $s$, $x$, $y$, $x'$, $y'$ for
$s_i$, $x_i(a)$, $y_i(b)$, $x_i(a')$, $y_i(b')$. If $s=0$, $e^{t\Lambda_i}$ is the local dephasing of
step~4 and nothing else is needed; let $s>0$.

\emph{The Gaussian variables.} Take real Gaussian variables $(\eta,\zeta,\eta',\zeta')$ of mean zero with
covariance, in the order $(\eta,\zeta\,|\,\eta',\zeta')$,
\begin{equation}
  t\begin{pmatrix}A&K\\K^{T}&B\end{pmatrix},\qquad K=sJ,\quad A=B=s|J|,\qquad
  J=\begin{pmatrix}0&\tfrac12\\ \tfrac12&C\end{pmatrix},
\end{equation}
where $|J|=(1+C^2)^{-1/2}\big(\begin{smallmatrix}1/2&C/2\\C/2&1/2+C^2\end{smallmatrix}\big)$, with entries
$A_{00}$, $A_{01}=A_{10}$, $A_{11}$ of $A$ in this order. The expression for $|J|$ follows from $J^2=CJ+\tfrac14$ and the eigenvalues
$\tfrac12(C\pm\sqrt{1+C^2})$ of $J$, which give $|J|=(J^2+\tfrac14)/\sqrt{1+C^2}$; its trace is
$\sqrt{1+C^2}$. The covariance is positive semidefinite because $|J|\pm J\geq0$: its quadratic form on
$(u,w)$ is $\tfrac s2(u+w)^T(|J|+J)(u+w)+\tfrac s2(u-w)^T(|J|-J)(u-w)$. The block $K$ is fixed by the
generator, as the next step shows; in particular $\mathrm{Cov}(\eta,\eta')=0$. The blocks $A$, $B$ are a
choice. With $v=tA_{00}=ts/(2\sqrt{1+C^2})$, the variables $\eta$ and $\eta'$ are independent, each of
variance $v$, and
$\mathrm{Cov}(\zeta,\eta)=tA_{01}=Cv$, $\mathrm{Cov}(\zeta,\eta')=tK_{10}=\sqrt{1+C^2}\,v$,
$\mathrm{Var}\,\zeta=tA_{11}=(1+2C^2)\,v$. Hence
$\mathrm{Var}\big(\zeta-C\eta-\sqrt{1+C^2}\,\eta'\big)=\big[(1+2C^2)-2C^2-2(1+C^2)+C^2+(1+C^2)\big]v=0$, and
the same with the roles of the parties exchanged:
\[
  \zeta=C\eta+\sqrt{1+C^2}\,\eta',\qquad\zeta'=\sqrt{1+C^2}\,\eta+C\eta'\qquad\text{almost surely.}
\]
The conditional law of the kicks $(\zeta,\zeta')$ given the outcomes $(\eta,\eta')$ is a point mass: the
covariance has rank two, and no randomness shared in advance is needed.

\emph{The local operations.} Let $p_v$ be the density of $\eta$. The Kraus operators of
step~1 are
\[
  M_\eta=p_v(\eta)^{1/2}\sum_ae^{\eta x(a)-vx(a)^2}|a\rangle\langle a|,\quad
  \int\! M_\eta^\dagger M_\eta\,d\eta=\sum_a|a\rangle\langle a|\,e^{-2vx(a)^2}\!\!\int\! p_v(\eta)\,e^{2\eta x(a)}d\eta=1 ;
\]
they are complete because $\mathbb E\,e^{2\eta x}=e^{2vx^2}$. Let $N_{\eta'}$ be the same
for $B$, and $U_A=\sum_ae^{i\zeta x(a)}|a\rangle\langle a|$, $U_B=\sum_be^{i\zeta'y(b)}|b\rangle\langle b|$
the unitaries of step~3, with $\zeta$, $\zeta'$ the functions of $(\eta,\eta')$ above. On the state
$\rho_0$ the outcomes $(\eta,\eta')$ occur with the density
$P=\operatorname{tr}[(M_\eta\otimes N_{\eta'})\rho_0(M_\eta\otimes N_{\eta'})^\dagger]$, which depends on
$\rho_0$ and is not $p_v(\eta)p_v(\eta')$. The state after step~3, averaged over the outcomes as they
actually occur, is
\[
  \int\!\!\int P\;\frac{W\rho_0W^\dagger}{P}\,d\eta\,d\eta'=\int\!\!\int W\rho_0W^\dagger\,d\eta\,d\eta',
  \qquad W=U_AM_\eta\otimes U_BN_{\eta'} :
\]
the density cancels against the normalisation of the conditional states, and what is left is the average
of the unnormalised terms, in which $\eta$, $\eta'$ carry the fixed weights $p_v(\eta)p_v(\eta')$ contained
in $W$. This average multiplies $\rho_0(ab,a'b')$ by
$\mathbb E\,e^{Z}\,e^{-v(x^2+x'^2+y^2+y'^2)}$, with
$Z=\eta(x+x')+i\zeta(x-x')+\eta'(y+y')+i\zeta'(y-y')$ and the expectation over the Gaussian law above.

\emph{The multiplier.} With $\mathbb E\,e^Z=e^{\mathbb E[Z^2]/2}$, the block $K$ contributes to
$\tfrac12\mathbb E[Z^2]$ the terms $tK_{00}(x+x')(y+y')+itK_{01}(x+x')(y-y')+itK_{10}(x-x')(y+y')
-tK_{11}(x-x')(y-y')$. Since $(x+x')(y-y')+(x-x')(y+y')=2(xy-x'y')$, they equal the cross terms of
$t\Lambda_i$ if and only if $K_{00}=0$, $K_{01}=K_{10}=s/2$ and $K_{11}=Cs$, that is, $K=sJ$. Then
\begin{equation}
  \begin{split}
  &\mathbb E\,e^{Z}\,e^{-v(x^2+x'^2+y^2+y'^2)}\\
  &\qquad=\exp\Big\{ts\big[i(xy-x'y')-C(x-x')(y-y')\big]\Big\}\,L(x,x')\,L(y,y'),
  \end{split}
\end{equation}
where the local factor collects the block $A$ and the damping of the Kraus operators,
$\log L(x,x')=t\big[\tfrac12A_{00}(x+x')^2+iA_{01}(x^2-x'^2)-\tfrac12A_{11}(x-x')^2\big]-tA_{00}(x^2+x'^2)$.
Because $\tfrac12(x+x')^2-(x^2+x'^2)=-\tfrac12(x-x')^2$,
\begin{equation}
  L(x,x')=\exp\Big\{-\frac t2\,s\sqrt{1+C^2}\,(x-x')^2+it\,\frac{Cs}{2\sqrt{1+C^2}}\,(x^2-x'^2)\Big\},
\end{equation}
with $A_{00}+A_{11}=\operatorname{tr}A=s\operatorname{tr}|J|=s\sqrt{1+C^2}$. The second term of the exponent is the unitary $e^{itA_{01}X^2}$, which the correcting unitary
$e^{-itA_{01}X^2}$ of step~5 removes. The first is a dephasing at the rate $s\sqrt{1+C^2}$, where
$\Lambda_i$ has the rate $C$. Steps 1--3 and~5 therefore give $e^{t\Lambda_i}$ divided by
$\exp\{-\tfrac t2(C-s\sqrt{1+C^2})[(x-x')^2+(y-y')^2]\}$: a local dephasing at the leftover rate
$C-s\sqrt{1+C^2}$ on each side is still to be applied. If $s\sqrt{1+C^2}\leq C$ this is step~4,
$\exp\{-\tfrac t2(C-s\sqrt{1+C^2})(x-x')^2\}=\mathbb E\,e^{i\theta(x-x')}$ for a Gaussian $\theta$ of
variance $t(C-s\sqrt{1+C^2})$, a mixture of local unitaries. (Up to diagonal factors it is the multiplier
$\exp\{t(C-s\sqrt{1+C^2})xx'\}$ of the proof sketch, positive semidefinite by the Schur product
theorem~\cite{HornJohnson2013}.) Taking all $i$ together, with $W$, $\theta$, $\theta'$ now carrying all
coordinates and $V_A$, $V_B$ the fixed unitaries of step~5,
\begin{equation}
  \rho_t=(V_A\otimes V_B)\;\mathbb E_{\theta,\theta'}\!\int\!\!\int
  \big(e^{i\theta\cdot X}\otimes e^{i\theta'\cdot Y}\big)\,W\rho_0W^\dagger\,
  \big(e^{i\theta\cdot X}\otimes e^{i\theta'\cdot Y}\big)^\dagger d\eta\,d\eta'\;(V_A\otimes V_B)^\dagger .
\end{equation}

\emph{Conclusion.} Each step acts on one body; the only communication is the exchange of $\eta$ and
$\eta'$, after both measurements and before any conditioned operation. This is Theorem~\ref{thm:locc}.
Binning the outcomes, with the unitaries of step~3 evaluated at the centre of each bin and one bin for the
tails, gives protocols with finitely many outcomes that converge to it, since the unitaries are continuous
in $(\eta,\eta')$ and the dimension is finite. Every term of the last display is a product of local
completely positive maps and the whole is trace preserving, so the evolution is a separable operation and
separable states go to separable states. Interleaved local channels and the
Lie--Trotter limit in finite dimension, with the separable set closed, give the last statement of
Theorem~\ref{thm:criterion}(b). The
construction needs only that the Gram matrices $f_A$, $f_B$ are non-singular (distinct branches); it holds
for any number of branches, any initial state and every $t\geq0$. If $s_1=\rmax>\sth$ the displays above
still hold, but the leftover rate of the first pair is negative: for two branches with
$x_1(a)\neq x_1(a')$ (they exist, because $x_1(a_0)=0$ and $e_1\neq0$ lies in $V_A$) the multiplier $\exp\{+\tfrac t2|C-s_1\sqrt{1+C^2}|(x-x')^2\}$ has a two-by-two minor
with negative determinant, so it is not positive semidefinite, step~4 is not a completely positive map,
and the construction fails; part (a) shows the state entangled. \qed

\paragraph{Dictionary for Remark~\ref{rem:wpp}.} Each $\Lambda_i$ in Eq.~\eqref{eq:pairs} is the generator
of Lemma~3 of~\cite{WangPedernalesPlenio2026} with $O_A=\sum_ax_i(a)|a\rangle\langle a|$,
$O_B=\sum_by_i(b)|b\rangle\langle b|$, coupling $\lambda=-s_i$, local rates $\Gamma_A=\Gamma_B=C$ and cross
rate $\Gamma_{AB}=-Cs_i$ (in units $Gm^2/\hbar\sigma$). Their lemma makes $e^{t\Lambda_i}$ separable when
$\lambda^2+\Gamma_{AB}^2\leq\Gamma_A\Gamma_B$, which is $s_i\sqrt{1+C^2}\leq C$.
Their condition for a realisation by measurement and feedback, $\lambda^2\leq(\Gamma_A-|\Gamma_{AB}|)
(\Gamma_B-|\Gamma_{AB}|)$, is $s_i\leq C/(1+C)$. The construction above does not use the relation between
the rates that is special to the model. For their generator with arbitrary rates, take
$K=\big(\begin{smallmatrix}0&-\lambda/2\\-\lambda/2&-\Gamma_{AB}\end{smallmatrix}\big)$, $A=\alpha|K|$ and
$B=|K|/\alpha$ with $\alpha=\sqrt{\Gamma_A/\Gamma_B}$, the kicks drawn from the conditional law given both
outcomes, and correcting unitaries $e^{-itA_{01}O_A^2}$, $e^{-itB_{01}O_B^2}$. The leftover dephasing rates
are $\Gamma_A-\alpha\operatorname{tr}|K|$ and $\Gamma_B-\operatorname{tr}|K|/\alpha$ with
$\operatorname{tr}|K|=\sqrt{\lambda^2+\Gamma_{AB}^2}$, and both are non-negative exactly when
$\lambda^2+\Gamma_{AB}^2\leq\Gamma_A\Gamma_B$, the separability condition.

\paragraph{Wavefunctions.} For wavefunctions only the entangling half of the criterion survives: a witness
with bounded patterns, on regions where the wavefunctions do not vanish, makes the state entangled at once.

\begin{theorem}[Wavefunctions, entangling direction]
\label{thm:continuum}
Let $\psi_A,\psi_B\in L^2(\mathbb R^3)$ and $H=0$. Suppose there are bounded neutral $q_1$, $q_2$, supported
on sets of finite measure on which $|\psi_A|,|\psi_B|\geq\varepsilon>0$, with
$C\ip{q_1}{q_1}+C\ip{q_2}{q_2}-2\,\mathrm{Re}[(C+i)\ip{q_1}{q_2}]<0$ in the smeared Coulomb form. Then
$\rho_t$ is entangled for all sufficiently small $t>0$.
\end{theorem}

\begin{proof}
The kernel $\Lambda$ is bounded ($|f|\leq f_0$). With $c=q_1\otimes|\psi_B|^2+|\psi_A|^2\otimes q_2\in L^1$ and
$\chi=c/\tilde\Psi^*\in L^2$, $\langle\chi|\rho_t^{T_1}|\chi\rangle=\int\!\!\int\bar c\,c\,e^{t\Lambda}
=t\,(\text{negative})+O(t^2\|c\|_1^2)$. A separable state has a positive partial transpose, whose quadratic
form is non-negative.
\end{proof}

Since the smeared point charges of any open set span the Coulomb space (their potentials are real-analytic),
such $q_1$, $q_2$ exist for every pair of supports with interior and every separation.

\section{Proofs of the bounds}
\label{app:bounds}

Lengths are in units of $\sigma$ unless stated.

\paragraph{Proof of Theorem~\ref{thm:parallel}.} $h(x)=f(\sqrt x)=\pi^{-1/2}\int_0^1e^{-xu^2/4}du$ is a mixture of
decaying exponentials: decreasing, convex and log-convex. Put $x=|r|^2$, $y=|w|^2$, $P=|r-w|^2$,
$Q=|r+w|^2$, so $P+Q=2x+2y$, and $N=2h(x)-h(P)-h(Q)$, $s=|N|/(2D(|w|))$. If $N>0$: convexity gives
$h(P)+h(Q)\geq2h(x+y)$, log-convexity $h(x+y)h(0)\geq h(x)h(y)$, so
$N\leq2[h(x)-h(x+y)]\leq2(f(|r|)/f_0)\,D(|w|)$, and $|r|\geq d$. If $N<0$: (i) $-N$ is the second difference of
$t\mapsto f(|r+tw|)$ at $t=-1,0,1$, hence $\leq|w|^2\Lambda_+$, with $\Lambda_+$ the largest Hessian
eigenvalue of $f$ over space, which is $\max f''$ because $f'<0$; (ii) with $P\leq Q$ the parallelogram law
gives $Q\geq x$, so $-N\leq h(P)-h(x)\leq f(d)$. For $|w|\geq L_{1/2}$, (ii) gives $-N/(2D)\leq f(d)/f_0$.
For $|w|\leq L_{1/2}$, (i) gives $-N/(2D)\leq\Lambda_+|w|^2/(2D(|w|))\leq\Lambda_+L_{1/2}^2/f_0$, because
$L^2/D(L)$ is increasing ($D(L)/L^2$ is a difference quotient of the convex $h$). The transversal family with
$L\to\infty$ approaches $f(d)/f_0$ from below. \qed

\paragraph{Proof of Proposition~\ref{prop:ceilings}.} Write $N=\psi(b_1)-\psi(b_2)$ with
$\psi(b)=f(|b-a_1|)-f(|b-a_2|)$. (i) $|\psi|\leq g_dL_A$ with $g_d=\sup_{r\geq d}|f'|$. (ii)
$|\psi|\leq m_d(L_A)$, $m_d(L)=\sup_{r\geq d}[f(r)-f(r+L)]$. The same with $A$ and $B$ exchanged. (iii) $N$
is a double difference, so $|N|\leq L_AL_B\sup\|\nabla^2f\|$ over the parallelogram of difference vectors, on
which $|x|\geq d$ at slab separation and $|x|\geq d-(L_A+L_B)/2$ at closest approach; $\|\nabla^2f\|=
\max(|f''|,|f'|/r)\leq\kappa_0$. Then
\begin{equation}
  s\leq\frac{\min\{2g_dL_A,\,2g_dL_B,\,2m_d(L_A),\,2m_d(L_B),\,HL_AL_B\}}{2\sqrt{D(L_A)D(L_B)}},
\end{equation}
with $H$ the supremum in (iii), maximised over
$(L_A,L_B)$ with cell bounds (numerators at the upper corner, denominators at the lower corner of each cell
of a geometric grid of ratio $1.01$, a last cell for $L>400\,\sigma$), using that $L/\sqrt{D(L)}$, $m_d$ and
$D$ are monotone. The suprema over $r$ are taken on grids, and the whole evaluation is in floating point
without interval arithmetic. The bound is non-increasing in $d$. It is $0.70456$ at $2.75\,\sigma$ (slab)
and $0.70457$ at $3.78\,\sigma$ (closest approach), $0.36\%$ below $1/\sqrt2$, and exceeds $1/\sqrt2$ at
$2.735\,\sigma$ ($0.70875$) and $3.765\,\sigma$ ($0.71019$). \qed

\paragraph{The numerical search over two-branch geometries.} Differential evolution followed by
Nelder--Mead, over several parametrisations of the two branch pairs with the separation constraint built in,
found nothing above $f(d)/f_0$ at slab separation, or above $\max(f(d)/f_0,\text{straddle limit})$ at
closest approach. This supports, but does not prove, that the closed forms of Table~\ref{tab:twobranch} are
the suprema over all two-branch geometries.

\paragraph{Proof of Theorem~\ref{thm:nodistance}.} Smearing lowers the self-energy, so $\ip{q}{q}\leq16/(3\pi a)$
per unit-charge uniform disc; $f(r)\geq\operatorname{erf}(d/2\sigma)/r$ for $r\geq d$; and for unsmeared
coaxial discs $E(0)-E(d)=\int\frac{d^2k}{(2\pi)^2}\frac{2\pi}{k}|\hat q|^2(1-e^{-kd})\leq2\pi d\int q^2
=2d/a^2$. The far copies, which face each other at the same gap, make the pattern neutral without changing the ratio; this proves~\eqref{eq:discbound}. For
the first statement at arbitrary $d$ and $C$, let $A$ carry a uniform planar lattice patch (with in-plane
distances $\Delta_{jj'}$) and its far copy, and $B$ the same patch and far copy translated by $d$ along the normal. The
same Fourier estimate, with the smeared kernel, gives
$1-\rmax\leq(d/2\sigma^2)\sum_{jj'}e^{-\Delta^2_{jj'}/4\sigma^2}/\sum_{jj'}f(\Delta_{jj'})$; the numerator grows
like the number of points and the denominator like its square times $f$ of the patch size, so the right side
tends to zero for growing patches. As wavefunctions, discs of small thickness inherit a strict inequality by
continuity of the bounded smeared kernel. \qed

\paragraph{Derivation of the extent law.} For charges on coaxial unit discs at gap $\delta$ ($\sigma\to0$),
the mutual energy is, up to a common constant, $E(\delta)=\int_0^\infty e^{-k\delta}\hat q(k)^2dk$, with
$\hat q$ the Hankel transform of the charge. Writing an axisymmetric charge through its Abel transform,
$\hat q(k)=\int_0^1g(t)\cos(kt)\,dt$ with $g$ extended evenly to $(-1,1)$, gives
$E(0)=(\pi/2)\int_0^1g^2$ and $E(\delta)=(\pi/2)\int_0^1g\,T_\delta g$, with $T_\delta$ of
Eq.~\eqref{eq:love}, the operator of Love's integral equation~\cite{Love1949}. The canonical correlation is
the top eigenvalue of $T_\delta$ on even functions. The uniform disc is $g(t)=\sqrt{1-t^2}$. Its Rayleigh
quotient is $\Phi(a/d)$, so the uniform pattern is a witness if and only if
\begin{equation}
  \Phi(a/d)>\sth,\qquad \Phi(x)=\frac{3\pi}{16}\int_0^\infty\Big(\frac{2J_1(u)}{u}\Big)^2e^{-u/x}\,du .
  \label{eq:Phi}
\end{equation}

\paragraph{Proof of Theorem~\ref{thm:ratebounds}.} (i) $C\ip{q_1}{q_1}+C\ip{q_2}{q_2}\geq2C|\ip{q_1}{q_2}|/\rmax$, so the
numerator of~\eqref{eq:rate} is $\geq-2(1-\theta)\sqrt{1+C^2}|\ip{q_1}{q_2}|$, and
$|\ip{q_1}{q_2}|\leq f(d)\|q_1\|_1\|q_2\|_1\leq\tfrac12f(d)(\sum|q_1|^2/p+\sum|q_2|^2/r)$ by Cauchy--Schwarz.
(ii) For charges at depths $z\leq0$ and $z'\geq d$, $\ip{q_1}{q_2}=\int\frac{d^2k}{(2\pi)^2}\frac{2\pi}{k}
e^{-kd}\bar A_1A_2$ with $A_1(k)=\int dz\,e^{kz}\hat q_1(k,z)$, $|A_1|\leq\|q_1\|_1$, and
$\ip{q_1}{q_1}\geq\int\frac{d^2k}{(2\pi)^2}\frac{2\pi}{k}|A_1|^2$, because $e^{-k|z-z'|}-e^{k(z+z')}$ is $2k$ times
the Dirichlet Green function of $-\partial_z^2+k^2$ on the half-line, a positive kernel. Then mode by mode
the numerator is at least $-\int\frac{d^2k}{(2\pi)^2}\frac{2\pi}{k}[\sqrt{1+C^2}e^{-kd}-C]_+(|A_1|^2+|A_2|^2)$,
and $\int_0^\infty[\sqrt{1+C^2}e^{-kd}-C]_+dk=B(C)/d$. With smearing, for planar supports, $e^{-kz}$ is replaced
by $w(k,z)=\tfrac12[e^{-kz}\operatorname{erfc}(\sigma k-z/2\sigma)+e^{kz}\operatorname{erfc}(\sigma k+z/2\sigma)]$,
which gives the finite-$\sigma$ value of Table~\ref{tab:constants}. \qed

\paragraph{Gaussian sheets.} For the explicit states of Section~\ref{sec:rate}, a Gaussian sheet of rms
width $b$ facing the sheet of the other mass at gap $d$ ($\sigma\to0$, zero thickness), the same mode
formula gives the rate of the witness proportional to the sheet profile. Maximised over the width, it is
\begin{equation}
  \kappa_G=\max_{y}\ \frac{\sqrt\pi}{2}\,y\big[\sqrt{1+C^2}\,e^{y^2}\operatorname{erfc}(y)-C\big],\qquad y=\frac{d}{2b}.
  \label{eq:kappaG}
\end{equation}

\paragraph{Proof of Theorem~\ref{thm:negativity}.} Let $\Lambda_\theta$ be $\Lambda$ with $F$ replaced by $\theta F$ in
the Hamiltonian and in the correlated noise, local dephasing unchanged, and
$\rho_t^\theta=\rho_0\circ e^{t'\Lambda_\theta}$. Its canonical correlations are $\theta s_i\leq\sth$, so by
Remark~\ref{rem:general} $\rho_t^\theta$ is separable and $(\rho_t^\theta)^{T_1}\geq0$. Now
$\rho_t=\rho_t^\theta\circ M$ with $M=\exp[t'(1-\theta)(i\epsilon-C\delta)]$, so by Weyl's inequality
$\lambda_{\min}(\rho_t^{T_1})\geq-\|\rho_t^\theta\circ(M-1)\|_{\rm HS}$, the Hilbert--Schmidt norm being
invariant under partial transposition. Entrywise $|\rho_t^\theta|=(p_ap_{a'}r_br_{b'})^{1/2}
e^{-t'C(D_A+D_B+\theta\delta)}$ and $|M-1|\leq t'(1-\theta)(\epsilon^2+C^2\delta^2)^{1/2}
\max(1,e^{-t'(1-\theta)C\delta})$; every exponent is non-positive since
$D_A+D_B+\delta=\tfrac12\|g_a-g_{a'}+g_b-g_{b'}\|^2\geq0$. For the corollary: terms with $a\neq a'$, $b\neq b'$
have $C^2\delta^2+\epsilon^2\leq4C^2f(d)^2$ (for $C\geq1/\sqrt3$) and exponent $\geq2D_\ell-2f(d)$; terms with
one index pair equal have $\delta=0$, $|\epsilon|\leq f(d)$, exponent $\geq D_\ell$ and weight $\sum p^2$ or
$\sum r^2$; and $\sup_tte^{-\alpha t}=1/(e\alpha)$. For $\ell,d\gg\sigma$, $D_\ell\to f_0=1/\sqrt\pi$ and
$\sum p^2,\sum r^2\to0$. \qed

\section{Numerical values}
\label{app:values}

This appendix collects the precise values behind the rounded numbers of the main text. Lengths are in units
of $\sigma$ unless stated, and point masses are assumed except where $\seff$ appears. Every entry is a root,
a maximum or a top eigenvalue of a formula stated in the text.

\begin{table}[h]
\centering
\caption{Constants that enter the theorems, the rate bounds and the estimates of the main text, with the
place where each is used. Values are at $C=1$ unless stated.}
\label{tab:constants}
\small
\begin{tabular}{lll}
\toprule
quantity & where & value\\
\midrule
$\Lambda_+=\max f''$ & Theorem~\ref{thm:parallel} & $0.311326\,\kappa_0$, at $r=3.2273\,\sigma$\\
$L_{1/2}$, $f(L_{1/2})=f_0/2$ & Theorem~\ref{thm:parallel} & $3.497418\,\sigma$\\
$c_*=\Lambda_+L_{1/2}^2/f_0$ & Theorem~\ref{thm:parallel} & $0.634687$; $\sth(C)\geq c_*$ for $C\geq0.8213$\\
straddle above transversal & Table~\ref{tab:twobranch} & for $d<3.699\,\sigma$, i.e.\ every $C>0.5396$\\
sufficient extent, uniform discs & Theorem~\ref{thm:nodistance} & $a/d>4.022$ ($d\gg\sigma$)\\
$\kappa$, any product state & Theorem~\ref{thm:ratebounds}(i) & $\leq\sqrt2-1=0.4142$\\
slab ceiling $B(1)$ & Eq.~\eqref{eq:BC} & $0.067640$\\
planar ceiling at $d=3\,\sigma$ (finite $\sigma$) & Appendix~\ref{app:bounds} & $0.104$\\
Gaussian sheets $\kappa_G$ & Eq.~\eqref{eq:kappaG} & $0.027108$ at $b=3.15\,d$; zero for $b/d\leq1.465$\\
optimised sheet $\kappa_*$ & this appendix & $0.027747$ on a disc of radius $7.390\,d$\\
uniform disc, uniform witness & Fig.~\ref{fig:rate} & $\kappa=0.0264$ at $a=6.12\,d$\\
$1/\Rr$, slab ceiling; Gaussian sheets & Eq.~\eqref{eq:ratio} & $8.3\,d/\seff$; $20.8\,d/\seff$\\
negativity bound, $\ell,d\gg\sigma$ & Theorem~\ref{thm:negativity} & $0.191\,\sigma/d$; $0.069\,\sigma/d$ at $C=2$\\
peak by the law, Gaussian sheets & Eq.~\eqref{eq:law} & $8.8\times10^{-3}\,\seff/d$\\
peak by the law, slab ceiling & Eq.~\eqref{eq:law} & $2.2\times10^{-2}\,\seff/d$\\
\bottomrule
\end{tabular}
\end{table}

\begin{table}[h]
\centering
\caption{Dependence on the noise strength $C$. Two-branch critical distances (in units of $\sigma$) of the
transversal ($L\to\infty$) and straddle families; the threshold on $\sigma$ above which the design
of~\cite{Bose2017} is entangled; and the smallest $a/d$ for which discs of radius $a$ at gap $d$ (each with
a far copy, $\sigma\ll d$) are entangled, for the uniform pattern, Eq.~\eqref{eq:Phi}, and the optimal
axisymmetric pattern, Eq.~\eqref{eq:love}.}
\label{tab:Cdep}
\small
\begin{tabular}{cccccc}
\toprule
$C$ & transversal & straddle & design, $\sigma>$ & uniform pattern & optimal pattern\\
\midrule
1 & 2.2109 & 2.7381 & $524.494~\mu$m & 2.8316 & 2.7706\\
1.25 & 1.8203 & 2.4425 & $617~\mu$m & 4.1316 & 4.0642\\
2 & 1.1845 & 1.9106 & $910~\mu$m & 9.7539 & 9.6453\\
5 & 0.4870 & 1.1832 & $2158~\mu$m & 58.810 & 58.041\\
\bottomrule
\end{tabular}
\end{table}

\begin{table}[h]
\centering
\caption{The ratio $\Rr=\Gent/\Gsat$ in units of $\seff/d$. The first column is the Gaussian sheet of
Eq.~\eqref{eq:kappaG} ($\sigma\to0$, zero thickness); the second the slab bound~\eqref{eq:BC} ($\sigma\ll d$);
the third Theorem~\ref{thm:ratebounds}(i), any product state, any $\sigma$.}
\label{tab:ratio}
\small
\begin{tabular}{cccc}
\toprule
$C$ & Gaussian sheets & slab-separated, ceiling & any product state, ceiling\\
\midrule
1 & 0.0480 & 0.120 & 0.734\\
1.25 & 0.0235 & 0.0590 & 0.497\\
2 & 0.00453 & 0.0115 & 0.209\\
5 & 0.000135 & 0.00034 & 0.035\\
\bottomrule
\end{tabular}
\end{table}

\paragraph{The optimised sheet.} For a positive radial density on a disc of radius $a$, with far copy, in
the limits $\sigma\to0$ and zero thickness, write the density through its Abel transform $\gamma$ on
$[0,a]$. The rate functional is then $(\pi C/2)\,[\beta\langle\gamma,T\gamma\rangle-\langle\gamma,\gamma\rangle]$,
$\beta=\sqrt{1+C^2}/C$, with $T$ the even block of Love's operator at unit gap, and its stationary point at
fixed total charge solves $(1-\beta T)\gamma_0=1$, with value $J(a)=-(\pi C/2)/\!\int\gamma_0$ and
$\kappa=J/2$. As the radius of the disc grows the stationary density stays positive until $a=a_*$, where
$\gamma_0(a_*)=0$ and its edge value vanishes; beyond $a_*$ it is negative at the edge. Then
$\kappa_*=J(a_*)/2$: at $C=1$, $a_*=7.390\,d$ and $\kappa_*=0.027747$, a ratio $0.0492\,\seff/d$; at $C=2$,
$\kappa_*=0.005238$, a ratio $0.00464\,\seff/d$. The radius $a_*$ is the dipolar threshold of the next
paragraph: translation in the plane is a symmetry, so the derivative of the optimal density, a neutral
dipolar pattern, is a null direction of the second variation, and the dipolar block is non-positive at the
optimum. That $\kappa_*$ is the supremum over all slab-separated
states is a conjecture. We have not proved here that mirror-image patterns on planar supports are optimal,
and within that class two things are missing: that the compensating charge is best removed to infinity,
which holds when the positive and negative parts of the pattern are at least $C\,d$ apart, where the
kernel $\sqrt{1+C^2}/\sqrt{r^2+d^2}-C/r$ is non-negative, and is otherwise open; and that the best positive
density is radial. Numerical searches over neutral and over non-radial patterns found nothing larger.

\paragraph{Extent.} At $C=1$ the optimal pattern needs a coherent diameter of $5.54$ gaps, the uniform one
$5.66$. At large $C$, $1-\Phi\simeq(3\pi/8)\,d/a$ gives $a/d\simeq(3\pi/4)C^2=2.356\,C^2$ for the uniform
pattern. Without the far copy, the best neutral pattern found on a single disc is dipolar, the odd block of
Love's operator: it needs $a/d>7.390$, a coherent diameter of $14.8$ gaps, against $a/d>11.34$ ($22.7$
gaps) for the best axisymmetric neutral pattern. For lattice patches with a far copy at $C=1$, the far copies
facing each other at gap $d$, the smallest number of point branches per mass that reaches the threshold is
$182$ ($15.2\,d/\sigma$) at $d=12\,\sigma$ and $338$ ($14.1\,d/\sigma$) at $d=24\,\sigma$ for hexagonal
patches, and $126$ ($10.5\,d/\sigma$) and $316$ ($13.2\,d/\sigma$) for disc-shaped cuts of the hexagonal
lattice, with spacing and radius optimised; the best spacing is comparable to $d$.

\paragraph{The leading-order law at finite $\xi$.} From
$n\lambda_{\min}\simeq e^{-2\tau}[e^\tau-1-\xi\tau]$, $n$ times the peak is $\xi/2e-0.239+O(1/\xi)$, and
it vanishes at $\xi=1$.

\paragraph{An explicit state.} Take for each mass a hexagonal patch of 19 point branches with spacing
$8\,\sigma$, plus its far copy (38 branches per mass), the two patches facing each other at slab separation
$d=3.52\,\sigma$ and the two far copies likewise, and $C=1$. Then $\rmax=0.813>\sth$, $\kappa=0.0258$, $\Rr=0.0130$ and
$\Rr/2e=2.4\times10^{-3}$. Exact diagonalisation of the $1444$-dimensional partial transpose gives a
smallest eigenvalue of $-1.6\times10^{-3}$ at $t'=0.5$, when each body's coherence is still $0.75$; the
peak lies below the large-$\xi$ value because this state is sparse. Unitary Newtonian gravity ($1/r$
coupling, no noise) on the same state reaches $-0.41$.

\paragraph{The design of~\cite{Bose2017}.} At $C=1$ the two-branch threshold is $\sigma>524.494~\mu$m. No
two-branch geometry with closest approach $200~\mu$m is entangled unless $\sigma>73.0~\mu$m (straddle) or
$90.5~\mu$m (slab), according to the numerical suprema of Section~\ref{sec:twobranch};
Proposition~\ref{prop:ceilings} guarantees $\sigma>52.9~\mu$m (any geometry) or $72.7~\mu$m (slab). For
$\sigma\ll R$ and $C=1$ the coherence time is $1/\Gsat=11.6$~ms, and over the $2.5$~s of the proposed
experiment the dephasing exponent is $216$; over the same time unitary Newtonian gravity gives the
two-branch design an entangling phase of $0.314$~rad. The best Gaussian sheet at $d=200~\mu$m has
$b\approx630~\mu$m, $\Rr=9.9\times10^{-5}$, and by Eq.~\eqref{eq:law} a peak negativity of
$1.8\times10^{-5}$ at $5.8$~ms.


\end{document}